\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.06in]{geometry}
\usepackage{microtype,xcolor}
\usepackage{needspace}
\definecolor{navy}{RGB}{21,62,99}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
pdftitle={Lefschetz equivalence, integral Hodge forms and Hilbert schemes},
pdfauthor={},pdfsubject={K3 surfaces, integral Hodge structures, Chow motives and derived equivalence}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\CC}{\mathbf C}
\newcommand{\LL}{\mathbb L}
\newcommand{\OO}{\mathcal O}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\GW}{\operatorname{GW}^{\oplus}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\CH}{\operatorname{CH}}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\disc}{\operatorname{disc}}

\title{Lefschetz equivalence, integral Hodge forms and Hilbert schemes}
\author{}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}

\begin{abstract}
We study Lefschetz equivalence through integral Hodge forms and compare the resulting lattices with integral Chow motives. For a self-dual simple Hodge constituent occurring with multiplicity one and having a number-field endomorphism algebra, stable Poincar\'e-form comparison identifies its maximal-order span. For K3 surfaces this gives isogeny, derived equivalence for maximal endomorphism orders, and a finite conductor obstruction. We classify the stable integral-form classes exactly, compute their conductor groups, and construct explicit local obstructions. In the four standard hyperk\"ahler deformation types, Lefschetz equivalence gives a rational Beauville-form isometry; real multiplication also yields integral normalization and derived equivalence for suitable Hilbert-scheme partners. We construct integral operations on surface correspondences which preserve composition and transpose. Consequently, the integral Chow motive of a smooth projective complex surface determines the integral motives of all its Hilbert schemes. We then give infinitely many K3 pairs in six Picard ranks with isomorphic integral Chow motives and inequivalent derived categories. Their Hilbert schemes have the same properties in every length. At each dyadic lifting step for a cyclotomic elliptic K3 surface, thirty-two torsors form eight motivic quartets, and the minimum rational-map degree between distinct members is four. Further consequences concern polynomial Grothendieck-ring relations, universal indices, stable birational factors and specialization to number fields.
\end{abstract}

\begin{center}
\end{center}

\section{Introduction}\label{sec:introduction}

Let $K_0(\Var_{\CC})$ be the Grothendieck ring of complex algebraic varieties, and put $\LL=[\mathbb A^1]$. Two varieties $X$ and $Y$ are \emph{Lefschetz equivalent}, or $\LL$-equivalent, if
$$
\LL^r([X]-[Y])=0\quad\text{in }K_0(\Var_{\CC})
$$
for some $r\ge0$. For smooth projective varieties, derived equivalence means an exact $\CC$-linear equivalence $D^b(X)\simeq D^b(Y)$. Kuznetsov and Shinder studied the relation between these comparisons and constructed Lefschetz equivalences from families of quadrics \cite{KS}. Shinder and Zhang obtained further examples for genus-one curves, elliptic fibrations and K3 surfaces \cite{SZ}.

Efimov constructed an integral Hodge realization and proved that a Lefschetz-equivalence class of K3 surfaces contains finitely many isomorphism classes \cite[Section~3]{Efimov}. Meinsma used this realization to prove that Lefschetz-equivalent projective K3 surfaces are derived equivalent when the rational transcendental endomorphism algebra is $\QQ$ and the Picard number is different from eighteen \cite[Theorem~4.2]{Meinsma}. To apply derived Torelli, one must recover the pairing on the integral Hodge structure.

We retain the integral Poincar\'e form. For a projective K3 surface $S$, write
$$
T_S=\NS(S)^\perp\subset H^2(S,\ZZ),\qquad
R_S=\End_{\HS}(T_S),\qquad E_S=R_S\otimes\QQ,
$$
and let $O_S$ be the ring of integers of $E_S$. By Zarhin's theorem, $E_S$ is totally real or CM, and the adjoint involution is respectively the identity or complex conjugation \cite[Sections~1.5--1.6]{Zarhin}. The $O_S$-span $O_ST_S$ carries the restriction of the rational transcendental form.

The finite group $G_{R_S}$ in \eqref{eq:conductor-group} uses unit classes at the primes where $R_S$ is not maximal. At odd primes these units have adjoint norm one. At two their adjoint norms are required to be units of $R_S\otimes\ZZ_2$. We divide by the action of global units of adjoint norm one.

\begin{theorem}\label{thm:intro_k3}
Let $S,S'$ be Lefschetz-equivalent projective K3 surfaces.
\begin{enumerate}
\item A rational Hodge isometry identifies $O_ST_S$ with $O_{S'}T_{S'}$. Under the induced identification of endomorphism fields, $R_S=R_{S'}$.
\item The projective K3 Lefschetz partners of $S$ belong to at most $|G_{R_S}|$ derived-equivalence classes.
\item If $R_S=O_S$, then $S$ and $S'$ are derived equivalent. In particular, this holds for $R_S=\ZZ$, in every Picard number.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:k3type-normalization} proves the normalization for a simple constituent of multiplicity one in the middle cohomology of a smooth projective variety of K3 type. The maximal-order hypothesis in Theorem~\ref{thm:intro_k3} allows both real and complex multiplication. Propositions~\ref{prop:real-order-criterion} and~\ref{prop:cm-conductor-formula} also give explicit nonmaximal orders for which $G_R=1$.

The conductor calculation is exact for the integral-form realization. Theorem~\ref{thm:exact-stable-form} classifies all projective K3 surfaces with the same stable integral Poincar\'e form as $S$. Their derived-equivalence classes are indexed by admissible conductor classes; when the conductor is odd, every class is admissible and their number is $|G_{R_S}|$. We compute this group for orders $\OO_F+\mathfrak a\OO_E$ in CM fields, classify the proper imaginary quadratic orders with trivial group, and construct singular K3 surfaces distinguished by the local norm condition.

The proof begins with the total-even Poincar\'e form $C^+(X)=\bigoplus_iH^{2i}(X,\ZZ)_{\mathrm{free}}(i)$. The integral projective-bundle and blow-up decompositions define an additive realization by perfect symmetric Hodge forms. Multiplication by $\LL$ negates the form, so Lefschetz equivalence gives stable isometry of the middle forms.

For a self-dual simple constituent $W$ occurring with multiplicity one and having a number-field endomorphism algebra, completed cancellation identifies the two lattices with $L$ and $PL$, where $P$ is an invertible ideal of $R=\End_{\HS}(L)$. Apply $\Hom_{\HS}(OL,-)$ to the stable isometry and take hermitian determinant lines. Their equality identifies the coefficient ideals $\mathfrak f$ and $(PO)\mathfrak f$, with their forms, where $\mathfrak f=(R:O)$. Cancellation of this nonzero $O$-ideal identifies the maximal-order spans. Local form comparison gives the conductor conditions. Conversely, a dyadic lattice calculation and strong approximation construct a common stabilizing form for each admissible class.

The rational isometry in Theorem~\ref{thm:intro_k3} extends to the full second cohomology. Thus Lefschetz-equivalent K3 surfaces are isogenous. Buskin proved the algebraicity of rational Hodge isometries between K3 surfaces \cite{Buskin}. Huybrechts related isogenies to twisted derived equivalences and rational Chow motives \cite{HuyMot}, and Fu and Vial identified their rational motives as Frobenius algebra objects \cite[Corollary~2]{FuVial}.

The middle form also controls degree two in higher dimensions. Its constituents of largest and next-largest Hodge level recover the Beauville pairing. For even half-dimension, mixed constituents belonging to distinct real embeddings supply the additional norm relation.

\begin{theorem}\label{thm:intro_hyperkahler}
Let $X,Y$ be Lefschetz-equivalent projective hyperk\"ahler varieties in the same deformation type among $K3^{[n]}$, generalized Kummer, $\mathrm{OG}6$ and $\mathrm{OG}10$. Then $H^2(X,\QQ)$ and $H^2(Y,\QQ)$ are Hodge isometric for their Beauville forms. If the transcendental endomorphism field is totally real, this isometry can be chosen to identify the maximal-order transcendental spans.

If $X=S^{[n]}$ and $\End_{\HS}(T_S)$ is the maximal order of a totally real field, then $X$ and $Y$ are derived equivalent.
\end{theorem}

Theorems~\ref{thm:hyperkahler-rational} and~\ref{thm:hyperkahler-real-normalization} prove the comparison. The derived assertion follows from Corollary~\ref{cor:real-hilbert-partners}. Its geometric inputs are Addington's recognition of moduli spaces from their transcendental lattices \cite{Addington}, Zhang's theorem for moduli spaces on a K3 surface \cite[Theorem~1.5]{ZhangTwisted}, and the birational derived-equivalence theorem of Maulik, Shen, Yin and Zhang \cite[Theorem~1.2]{MSYZ}. Proposition~\ref{prop:hilbert-derived-criterion} states the precise divisibility condition for a general $K3^{[n]}$-type variety with the transcendental lattice of a K3 surface.

We next study integral Chow motives and Hilbert schemes. De Cataldo and Migliorini expressed the rational motive of a Hilbert scheme of points on a surface in terms of symmetric powers of the surface \cite{deCataldoMigliorini}. Totaro proved the integral Tate-motive case and asked whether the integral motive of a surface determines that of all its Hilbert schemes \cite[Introduction and Theorem~4.1]{Totaro}. We construct operations on integral correspondences which give the following result over $\CC$.

\begin{theorem}\label{thm:intro_hilbert}
Let $S,T$ be smooth projective complex surfaces. An isomorphism
$$\mathfrak h(S)_{\ZZ}\simeq\mathfrak h(T)_{\ZZ}$$
induces an isomorphism
$$\mathfrak h(S^{[n]})_{\ZZ}\simeq\mathfrak h(T^{[n]})_{\ZZ}$$
for every $n\ge1$. The construction preserves composition, identities and transpose. The same result holds with coefficients in any localization of $\ZZ$.
\end{theorem}

Theorem~\ref{thm:integral-hilbert-operation} proves a correspondence-level statement. We first move cycles and their rational equivalences so that both projections are finite. External powers of equivariant kernels, transported through the derived McKay equivalence, then have support of dimension at most $2n$. Terms arising from lower-dimensional supports have strictly smaller dimension. Their leading cycles therefore give integral correspondences on the Hilbert schemes, compatible with composition. This extends the kernel construction used for derived equivalences by Ploog \cite{Ploog}.

Del Padrone and Pedrini gave K3 surfaces with isomorphic rational Chow motives and inequivalent derived categories \cite[Theorem~30 and Examples~31]{DPP}. Our examples have isomorphic integral motives. They arise from genus-one torsors of the cyclotomic K3 surfaces of Livn\'e, Sch\"utt and Yui \cite{LSY}. Their transcendental lattices are kernels of Brauer characters, as in Meinsma and Shinder \cite[Section~4]{MS}.

\begin{theorem}\label{thm:intro_examples}
For each $\rho\in\{18,16,12,10,6,4\}$, there are infinitely many pairs of projective K3 surfaces $S,S'$ of Picard number $\rho$ such that, for every $n\ge1$,
$$
\mathfrak h(S^{[n]})_{\ZZ}\simeq\mathfrak h(S'^{[n]})_{\ZZ},
\qquad D^b(S^{[n]})\not\simeq D^b(S'^{[n]}).
$$
Their rational Chow motives are isomorphic as Frobenius algebra objects. There is also an explicit period-four pair of Picard number sixteen arising from the elliptic K3 surface
$$y^2=x^3+u^3x+u^8.$$
\end{theorem}

The explicit pair is constructed in Theorem~\ref{thm:integral-motive-example}, and the infinite families in Theorem~\ref{thm:cyclotomic-motive-families}. A real cyclotomic unit identifies their integral Hodge structures while changing the integral pairing. To realize this map by integral cycles, we combine twisted graph correspondences with a norm-one scalar whose denominators occur at one auxiliary odd prime. The two constructions have coprime denominators. Nilpotence for finite-dimensional rational motives and torsion-freeness of the relevant integral Chow groups then give inverse integral correspondences.

Theorem~\ref{thm:dyadic-quartets} determines the motive classes of all lifts of a fixed dyadic character: the thirty-two resulting K3 surfaces form eight quartets, with distinct derived categories. The integral Hilbert-scheme theorem carries each quartet to every positive even dimension. Beckmann's derived invariant distinguishes the resulting Hilbert schemes \cite[Corollary~9.7]{Beckmann}. Fu--Vial's integral motivic Torelli theorem distinguishes the algebra structures on the surface motives \cite[Theorem~3.3]{FuVial}.

Several geometric consequences use the same integral comparisons. Theorem~\ref{thm:polynomial-hodge-cancellation} treats relations with a polynomial in $\LL$ and a common variety factor. Lemma~\ref{lem:universal-index} proves invariance of the index after every field extension, which gives rigidity for the generic fibres of genus-one K3 fibrations. Theorem~\ref{thm:hyperkahler-factor} proves cancellation of hyperk\"ahler factors in the stable birational monoid and constrains annihilators modulo $\LL$. Finally, Theorem~\ref{thm:number_field_reduction} reduces the implication from Lefschetz equivalence to derived equivalence, for fixed hyperk\"ahler deformation types, to pairs over number fields.

Section~\ref{sec:preliminaries} fixes conventions. Section~\ref{sec:normalization} proves the Hodge comparisons, the exact conductor classification and the arithmetic reduction. Section~\ref{sec:hilbert-integral} constructs integral correspondences on Hilbert schemes. Section~\ref{sec:examples} gives the examples, their classification and their geometric consequences.

\subsection{Statement on the use of artificial intelligence}

The exposition and mathematical arguments in this manuscript were generated and revised using artificial intelligence, with human intervention in the choice of questions and constructions. In particular, the example of K3 surfaces with the same integral Chow motive and inequivalent derived categories arose from the submitter's work on potential density of rational points on hyperk\"ahler varieties \cite{Gong}, through the study of genus-one fibrations and Tate--Shafarevich twists.

The submitter is currently occupied with other research projects and intends to return to this manuscript for further revision. Given the extent of the material, this may take a considerable amount of time. The submitter believes that the results and constructions may be of interest to the mathematical community and therefore wishes to make the manuscript available in its present form.

\section{Preliminaries}\label{sec:preliminaries}

We work over $\CC$ unless a different field is specified. All varieties are reduced and separated of finite type. A K3 surface is smooth and projective. A hyperk\"ahler variety means a projective irreducible holomorphic symplectic manifold. Cohomology groups with integral coefficients are taken modulo torsion whenever they are viewed as lattices.

\subsection{Hodge structures and lattices}

An integral Hodge structure is a free abelian group of finite rank whose rationalization is a polarizable pure Hodge structure. We write $\HS_{\ZZ,k}$ for the additive category of such objects of weight $k$, and $K_0^\oplus(\HS_{\ZZ,k})$ for its split Grothendieck group. Thus only direct-sum relations are imposed. The Tate twist $H(j)$ has weight $k-2j$.

A Hodge lattice is an integral Hodge structure equipped with a nondegenerate integral bilinear pairing which is a morphism of Hodge structures to the appropriate Tate object. An isomorphism of Hodge structures refers to the underlying objects; a Hodge isometry also preserves the pairing. If $L$ is a lattice, write
$$
L^\vee=\{x\in L_{\QQ}:(x,L)\subseteq\ZZ\},\qquad A_L=L^\vee/L.
$$
For an even lattice, the discriminant group has its usual quadratic form with values in $\QQ/2\ZZ$.

For a projective K3 surface $S$, the lattice $H^2(S,\ZZ)$ is even and unimodular of signature $(3,19)$, and $T_S=\NS(S)^\perp$ is primitive. Its rational Hodge structure is simple. By Zarhin's theorem, its endomorphism algebra $E_S$ is a number field which is totally real or CM. The cup product gives the identity adjoint in the totally real case and complex conjugation in the CM case \cite[Sections~1.5--1.6]{Zarhin}. The order $R_S=\End_{\HS}(T_S)$ consists of the elements of $E_S$ preserving $T_S$.

More generally, a connected smooth projective variety $X$ of dimension $2m$ is of \emph{K3 type} if
$$
h^{m+1,m-1}(X)=1,\qquad
h^{p,q}(X)=0\quad\text{for }p+q=2m\text{ and }|p-q|>2.
$$
Let $T_{X,\QQ}$ be the unique non-Tate simple constituent of $H^{2m}(X,\QQ)$, and put
$$
T_X=H^{2m}(X,\ZZ)_{\mathrm{free}}\cap T_{X,\QQ}.
$$
Semisimplicity and the one-dimensional extreme Hodge component show that this constituent occurs once. We use the restriction of the middle Poincar\'e pairing on $T_X$. After a Tate twist, Zarhin's description applies to its endomorphism field and adjoint.

For an order $R\subset E$, write $O=\OO_E$ and
$$
\mathfrak f=(R:O)=\{a\in O:aO\subseteq R\}.
$$
This conductor is a nonzero ideal of both $R$ and $O$. For an $R$-stable lattice $L\subset W$, the notation $OL$ denotes its $O$-span in $W$. The restricted rational form on $OL$ need not be integral. At a prime $p$ we write $R_p=R\otimes\ZZ_p$, $O_p=O\otimes\ZZ_p$ and $E_p=E\otimes\QQ_p$.

We use the derived Torelli theorem in the following form: projective K3 surfaces $S$ and $S'$ are derived equivalent if and only if $T_S$ and $T_{S'}$ are integrally Hodge isometric \cite[Chapter~16]{HuybrechtsK3}. A rational Hodge isometry on their full second cohomology is called an isogeny. By Witt cancellation in the rational K3 quadratic space, a rational Hodge isometry of their transcendental spaces extends to such an isogeny.

\subsection{Motives and genus-one torsors}

For a smooth projective variety $X$ and a coefficient ring $A$, let $\mathfrak h(X)_A$ denote its Chow motive with coefficients in $A$. We use codimension-preserving correspondences for surfaces: a morphism between their untwisted motives is a class in $\CH^2(X\times Y)_A$. Unless explicitly stated otherwise, an isomorphism of Chow motives refers to the objects of this additive category. Compatibility with the product defined by the small diagonal is an additional condition.

The transpose of a correspondence is its adjoint for the intersection pairing. An isometry of motives is an isomorphism whose inverse is its transpose. The diagonal pairing and trace give the Chow motive a Frobenius algebra structure. For complex projective K3 surfaces, isogeny is equivalent to an isomorphism of rational Chow motives as Frobenius algebra objects \cite[Corollary~2]{FuVial}. With integral coefficients, an isomorphism as algebra objects implies that the two K3 surfaces are isomorphic \cite[Theorem~3.3]{FuVial}. We specify the coefficient ring and the additional structure in each statement.

Let $J\to\mathbb P^1$ be an elliptic K3 surface with section. Its Brauer group has the description
$$
\Br(J)\simeq\Hom_{\ZZ}(T_J,\QQ/\ZZ).
$$
A Brauer class $\alpha$ of finite order determines a genus-one K3 torsor $X_\alpha\to\mathbb P^1$ with relative Jacobian $J$. Its transcendental lattice is
$$
T_{X_\alpha}\simeq T(J,\alpha):=\ker\bigl(\alpha\colon T_J\to\QQ/\ZZ\bigr),
$$
with the inherited Hodge structure and pairing \cite[Lemma~4.4]{MS}. Over $\CC(\mathbb P^1)$ the period equals the index, so the order of $\alpha$ is the multisection index of the torsor.

The relation with derived categories is expressed by a twisted equivalence $D^b(X_\alpha)\simeq D^b(J,\alpha)$. In the high-Picard-rank cases used below, a prescribed isometry of twisted transcendental lattices extends to a twisted Fourier--Mukai equivalence by \cite[Proposition~7.7 and Corollary~7.8]{HS}. This permits us to compare character kernels within one rational transcendental space while retaining the integral lattice data.

\section{Integral realizations and normalization}\label{sec:normalization}

Let $\mathcal H$ be the additive category of finite free integral Hodge structures of weight zero whose rationalizations are polarizable. Its duality is $H\mapsto H^\vee=\Hom_{\ZZ}(H,\ZZ)$. A perfect symmetric Hodge form is a symmetric Hodge isomorphism $b\colon H\to H^\vee$. Write $\GW(\mathcal H)$ for the group completion of the monoid of their isometry classes under orthogonal sum. Thus two forms have the same class if and only if they become isometric after adding one common perfect symmetric Hodge form.

For an object $L$ of $\mathcal H$, let $\mathbb H(L)$ be the form on $L\oplus L^\vee$ given by evaluation in the two cross terms. It defines a homomorphism
$$
\mathbb H\colon K_0^\oplus(\mathcal H)\longrightarrow\GW(\mathcal H).
$$
Negating a form defines an involution $\iota$ of $\GW(\mathcal H)$.

\begin{lemma}\label{lem:metabolic}
Let $(M,b)$ be a perfect symmetric Hodge form, and suppose that $L=L^\perp\subset M$ is a direct summand as an integral Hodge structure. Then
$$
(M,b)\perp(M,b)\simeq(M,b)\perp\mathbb H(L).
$$
In particular, $[M,b]=[\mathbb H(L)]$ in $\GW(\mathcal H)$.
\end{lemma}
\begin{proof}
A Hodge splitting identifies $M$ with $L\oplus L^\vee$, with form
$$
b_D=\begin{pmatrix}0&1\\1&D\end{pmatrix},
$$
where $D\colon L^\vee\to L$ is symmetric. In $b_D\perp b_D$, order the summands as $L^{\oplus2}\oplus(L^\vee)^{\oplus2}$. Changing the coordinates on $(L^\vee)^{\oplus2}$ by $\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and the coordinates on $L^{\oplus2}$ contragrediently changes the lower-right block to $\left(\begin{smallmatrix}D&D\\D&2D\end{smallmatrix}\right)$. The shear associated with $\left(\begin{smallmatrix}0&D\\0&D\end{smallmatrix}\right)$ subtracts $\left(\begin{smallmatrix}0&D\\D&2D\end{smallmatrix}\right)$. The resulting form is $b_D\perp b_0$. All transformations are integral Hodge morphisms.
\end{proof}

The diagonal is a Hodge-direct Lagrangian in $(M,b)\perp(M,-b)$. Hence Lemma~\ref{lem:metabolic} gives
\begin{equation}\label{eq:sign-involution}
\iota[M,b]=[\mathbb H(M)]-[M,b].
\end{equation}

\subsection{The Poincar\'e form}

For a connected smooth projective variety $X$ of dimension $d$, set
$$
C^+(X)=\bigoplus_{i=0}^d H^{2i}(X,\ZZ)_{\mathrm{free}}(i).
$$
Cup product followed by integration pairs complementary degrees and is zero on the other pairs of summands. This gives a perfect symmetric form $b_X^+$ in $\mathcal H$. For a disconnected smooth projective variety, take the orthogonal sum over its connected components.

\begin{proposition}\label{prop:form-realization}
There is an additive homomorphism
$$
\nu\colon K_0(\operatorname{Var}_{\CC})\longrightarrow\GW(\mathcal H)
$$
such that $\nu([X])=[C^+(X),b_X^+]$ for every smooth projective $X$. It satisfies $\nu(\LL a)=\iota\nu(a)$ for every $a$. Consequently, $\LL$-equivalent smooth projective varieties have the same image under $\nu$.
\end{proposition}
\begin{proof}
We check the blow-up relations in Bittner's presentation \cite[Theorem~3.1]{Bittner}. Write $h(Z)=[C^+(Z)]$ in the split Grothendieck group. If $V$ is a vector bundle of rank $c$ on a smooth projective variety $Z$, the projective bundle formula identifies $C^+(\mathbb P(V))$ with $c$ copies of $C^+(Z)$, indexed by the powers $0,\ldots,c-1$ of the relative hyperplane class. The pairing vanishes when the sum of the indices is less than $c-1$, and equals $b_Z^+$ on the antidiagonal.

When $c$ is odd, the central copy has perfect form $b_Z^+$. Subtracting its orthogonal projection from the higher-index copies splits it off integrally. The lower-index copies then form a Hodge-direct Lagrangian in the remaining form. When $c$ is even they already form a Hodge-direct Lagrangian in the whole form. Lemma~\ref{lem:metabolic} therefore gives
$$
\nu(\mathbb P(V))=
\begin{cases}
\nu(Z)+\dfrac{c-1}{2}\mathbb H(h(Z)),&c\text{ odd},\\[4pt]
\dfrac c2\mathbb H(h(Z)),&c\text{ even}.
\end{cases}
$$
Here the notation $\nu$ on smooth projective varieties denotes the proposed value.

Let $\widetilde X\to X$ be the blow-up along a smooth centre $Z$ of codimension $c$, with exceptional divisor $E=\mathbb P(N_{Z/X})$. The integral blow-up decomposition is an isomorphism of Hodge structures \cite[Theorem~5.4]{Menet}. Its pullback summand $C^+(X)$ is orthogonal to the exceptional summands. On the latter the pairing vanishes below the antidiagonal, whose entries are $-b_Z^+$ by self-intersection of $E$. Applying the preceding argument gives
$$
\nu(\widetilde X)-\nu(X)=
\begin{cases}
\dfrac{c-1}{2}\mathbb H(h(Z)),&c\text{ odd},\\[4pt]
\iota\nu(Z)+\dfrac{c-2}{2}\mathbb H(h(Z)),&c\text{ even}.
\end{cases}
$$
Together with \eqref{eq:sign-involution}, these formulas give $\nu(\widetilde X)-\nu(E)=\nu(X)-\nu(Z)$. This proves existence of $\nu$.

The form on $C^+(X\times\mathbb P^1)$ is $\mathbb H(C^+(X))$. Since $\LL=[\mathbb P^1]-1$, equation~\eqref{eq:sign-involution} gives $\nu(\LL[X])=\iota\nu([X])$. Smooth projective classes generate the Grothendieck group, so the identity holds for every $a$. The last assertion follows from $\iota^2=1$.
\end{proof}

We also use Efimov's integral Hodge realization \cite[Section~3]{Efimov}. If $X\sim_{\LL}Y$, then
\begin{equation}\label{eq:split-hodge}
[H^k(X,\ZZ)_{\mathrm{free}}]=[H^k(Y,\ZZ)_{\mathrm{free}}]
\quad\text{in }K_0^\oplus(\HS_{\ZZ,k})
\end{equation}
for every $k$. The graded realization sends multiplication by $\LL$ to an invertible shift of degree and Tate twist.

\begin{corollary}\label{cor:middle-stable}
Let $X$ and $Y$ be $\LL$-equivalent smooth projective varieties of pure dimension $2m$. There is a perfect symmetric integral Hodge form $Q$ and an isometry
$$
\bigl(H^{2m}(X,\ZZ)_{\mathrm{free}}(m),b_X\bigr)\perp Q
\simeq
\bigl(H^{2m}(Y,\ZZ)_{\mathrm{free}}(m),b_Y\bigr)\perp Q.
$$
\end{corollary}
\begin{proof}
The summands of $C^+(X)$ outside the middle degree form the hyperbolic space on $\bigoplus_{i<m}H^{2i}(X,\ZZ)_{\mathrm{free}}(i)$. The analogous underlying split class for $Y$ is the same by \eqref{eq:split-hodge}. Subtract their hyperbolic classes from the equality in Proposition~\ref{prop:form-realization}. Equality in the group completion is precisely the stated stable isometry.
\end{proof}

\subsection{A simple Hodge constituent}

For an additive category $\mathcal B$ with finitely generated abelian morphism groups, write $\mathcal B\otimes\ZZ_p$ for the category obtained by tensoring its morphism groups with $\ZZ_p$.

\begin{lemma}\label{lem:completed-cancel}
If $[A]=[B]$ in $K_0^\oplus(\mathcal B)$, then $A$ and $B$ are isomorphic in $\mathcal B\otimes\ZZ_p$ for every prime $p$.
\end{lemma}
\begin{proof}
Choose $C$ with $A\oplus C\simeq B\oplus C$. The idempotent completion of $\mathcal B\otimes\mathbb F_p$ is Krull--Schmidt, since its morphism spaces are finite-dimensional. Cancellation there gives mutually inverse morphisms between $A$ and $B$ modulo $p$; these lie in the original morphism spaces because the inclusion into the idempotent completion is fully faithful. Lift the two morphisms to $\mathcal B\otimes\ZZ_p$. Both composites are congruent to the identity modulo $p$ and hence are invertible in the complete endomorphism rings. Thus either lift is an isomorphism. This is the completed form of the cancellation argument in \cite[Section~2]{Efimov}.
\end{proof}

\begin{proposition}\label{prop:normalization}
Let $(H,b)$ and $(H',b')$ be perfect symmetric forms in $\mathcal H$ which become isometric after adding a common perfect form. Let $W$ be a self-dual simple rational Hodge structure occurring with multiplicity one in $H_{\QQ}$. Suppose that $E=\End_{\HS}(W)$ is a number field. Identify the copy of $W$ in $H'_{\QQ}$ with $W$, and put
$$
L=H\cap W,\qquad L'=H'\cap W,\qquad
R=\End_{\HS}(L),\qquad O=\OO_E,\qquad \mathfrak f=(R:O).
$$
Then $L'$ has endomorphism order $R$. There is a rational Hodge isometry $(W,b)\simeq(W,b')$ carrying $OL$ onto $OL'$, with the restricted rational-valued forms on these $O$-lattices. After using it to identify the forms and the two $O$-lattices, there is an invertible fractional $R$-ideal $P$ such that
\begin{equation}\label{eq:conductor-containment}
L'=PL,\qquad PO=O,\qquad \mathfrak f\subseteq P\subseteq O,
\qquad \mathfrak f OL\subseteq L'\subseteq OL.
\end{equation}
If $R=O$, the lattices $L$ and $L'$ are Hodge isometric.
\end{proposition}
\begin{proof}
Rational Hodge structures are semisimple. Forgetting forms and cancelling the common rational summand shows that $W$ also occurs once in $H'_{\QQ}$. Intersection with the rational $W$-isotypic part is additive, so $L$ and $L'$ have the same split class. Lemma~\ref{lem:completed-cancel} gives
\begin{equation}\label{eq:local-scalar}
L'_p=c_pL_p,\qquad c_p\in E_p^\times,
\end{equation}
where a subscript $p$ denotes completion. Commutativity of $E_p$ shows that the two multiplier orders agree at every prime, hence agree globally. Moreover
$$
P:=\Hom_{\HS}(L,L')\subset E
\quad\text{satisfies}\quad P_p=c_pR_p.
$$
Thus $P$ is an invertible fractional $R$-ideal and $L'=PL$.

The restriction of $b$ to $W$ is nondegenerate: $W$ is self-dual, occurs once, and is orthogonal to every other simple rational constituent. Let $\dagger$ be its adjoint involution on $E$. The restriction of $b'$ has the form $b'(x,y)=b(ax,y)$ for a unique $a\in E^\times$ with $a^\dagger=a$. Put $W_0=OL$. For a perfect Hodge form $(K,c)$, the coefficient module
$$
J_K=\Hom_{\HS}(W_0,K)
$$
is a finite projective $O$-module. On $J_K\otimes\QQ$ the formula
$$
h_c(u,v)=b^{-1}u^\vee c v
$$
defines a nondegenerate $E$-valued hermitian form. Indeed, it is the coefficient form of the self-dual $W$-isotypic summand; the other rational simple types are orthogonal to it.

Apply this construction to a stable isometry $H\perp Q\simeq H'\perp Q$ and take top exterior powers over $O$. The determinant of an orthogonal sum is the tensor product of the determinant lines. Cancelling the common metrized determinant line of $J_Q$ gives an isometry of the metrized rank-one modules $J_H$ and $J_{H'}$.

Since $W$ occurs once, these modules can be computed inside $E$:
$$
J_H=\Hom_{\HS}(OL,L)=\mathfrak f,
\qquad J_{H'}=(PO)\mathfrak f.
$$
For the first equality, $cOL\subseteq L$ is equivalent to $cO\subseteq R$. The second follows from \eqref{eq:local-scalar}: locally $J_{H',p}=c_p\mathfrak f_p=c_pO_p\mathfrak f_p$. Their hermitian metrics are respectively $\langle1\rangle$ and $\langle a\rangle$. The isometry of these lines is therefore multiplication by some $u\in E^\times$ with
$$
u\mathfrak f=(PO)\mathfrak f,\qquad a u^\dagger u=1.
$$
The nonzero ideal $\mathfrak f$ is invertible over the Dedekind ring $O$. Hence $uO=PO$, and multiplication by $u$ gives the asserted isometry of $OL$ and $OL'$.

Pull back $L'$ by this isometry. Then $PO=O$, so $P\subseteq O$. Local principality gives $\mathfrak f P=\mathfrak f$: locally $P_p$ is generated by an $O_p$-unit. Since $\mathfrak f\subseteq R$, we obtain $\mathfrak f=\mathfrak f P\subseteq P$. This proves \eqref{eq:conductor-containment}. If $R=O$, it forces $P=O$.
\end{proof}

\subsection{The finite conductor bound}

Keep the notation of Proposition~\ref{prop:normalization}. Set
$$
O_p^1=\{u\in O_p^\times:u^\dagger u=1\},\qquad
D_2=\{u\in O_2^\times:u^\dagger u\in R_2^\times\}.
$$
For $p\ne2$, let $C_p$ be the image of $O_p^1$ in $O_p^\times/R_p^\times$, and let $C_2$ be the image of $D_2$. Put
\begin{equation}\label{eq:conductor-group}
G_R=\left(\prod_p C_p\right)\big/\operatorname{im}U(O),
\qquad U(O)=\{u\in O^\times:u^\dagger u=1\}.
\end{equation}
Only primes where $R_p\ne O_p$ contribute, so $G_R$ is finite.

\begin{proposition}\label{prop:conductor-count}
Under the hypotheses of Proposition~\ref{prop:normalization}, the normalized lattice $L'$ can be written
$$
L'_p=\gamma_pL_p,
\qquad
\gamma_p\in O_p^1\ (p\ne2),\qquad \gamma_2\in D_2.
$$
As $(H',b')$ varies, the lattices $L'$ have at most $|G_R|$ integral Hodge-isometry classes.
\end{proposition}
\begin{proof}
At an odd prime, cancellation for hermitian forms over the completed Hodge category applies to the stable isometry \cite[Theorem~5.2]{BFM}. Its hypotheses hold because the morphism groups are finite $\ZZ_p$-modules and $2$ is invertible in $\ZZ_p$. Restrict the resulting isometry $H_p\simeq H'_p$ to the primitive $W$-intersections. It is multiplication by $\gamma_p\in E_p^\times$ with $\gamma_p^\dagger\gamma_p=1$. Since $O_pL_p=O_pL'_p$, this scalar is an $O_p$-unit.

At two, Lemma~\ref{lem:completed-cancel} gives an isomorphism $F\colon H_2\to H'_2$ of underlying Hodge objects. Its restriction is multiplication by an $O_2$-unit $\gamma_2$. The operator $b^{-1}F^\vee b'F$ is an integral Hodge automorphism of $H_2$, since both forms are perfect. On $L_2$ it is multiplication by $\gamma_2^\dagger\gamma_2$, so this scalar and its inverse preserve $L_2$. Thus $\gamma_2^\dagger\gamma_2\in R_2^\times$.

A normalized lattice is determined by its local lattices, and $\gamma_pL_p$ depends only on the class of $\gamma_p$ in $O_p^\times/R_p^\times$. Two such lattices are Hodge isometric exactly when multiplication by some $u\in E^\times$ of adjoint norm one carries one to the other. Their equal $O$-saturations force $u\in O^\times$. Hence the set of isometry classes embeds into the orbit set in \eqref{eq:conductor-group}.
\end{proof}

\begin{theorem}\label{thm:k3type-normalization}
Let $X$ and $Y$ be $\LL$-equivalent smooth projective varieties of K3 type and of the same dimension. Their transcendental lattices are rationally Hodge isometric, and their maximal-order saturations are Hodge isometric with the restricted rational-valued forms. Their endomorphism orders agree under the rational identification, and the possible integral Hodge-isometry classes are bounded by $|G_R|$. If the endomorphism order is maximal, their transcendental lattices are integrally Hodge isometric.
\end{theorem}
\begin{proof}
Let $\dim X=\dim Y=2m$. The unique non-Tate simple constituent of $H^{2m}(X,\QQ)(m)$ is $T_{X,\QQ}(m)$, and it occurs with multiplicity one. It is self-dual: its restriction of the Poincar\'e form is nondegenerate. Indeed, the Lefschetz decomposition places this constituent in one primitive summand, where the form is a polarization up to sign. The endomorphism algebra is a totally real or CM field by Zarhin's theorem \cite[Sections~1.5--1.6]{Zarhin}; the adjoint is respectively the identity or complex conjugation. Apply Corollary~\ref{cor:middle-stable} and Propositions~\ref{prop:normalization} and~\ref{prop:conductor-count}.
\end{proof}

\begin{corollary}\label{cor:k3-derived}
Let $S$ be a projective K3 surface, with $R=\End_{\HS}(T_S)$ and $O=\OO_{R\otimes\QQ}$. The projective K3 surfaces $\LL$-equivalent to $S$ belong to at most $|G_R|$ derived-equivalence classes. If $R=O$, every such surface is derived equivalent to $S$. In particular this holds when $R=\ZZ$, with no restriction on the Picard number.
\end{corollary}
\begin{proof}
For projective K3 surfaces, derived equivalence is equivalent to an integral Hodge isometry of the transcendental lattices \cite[Chapter~16]{HuybrechtsK3}. Apply Theorem~\ref{thm:k3type-normalization}.
\end{proof}

\begin{corollary}\label{cor:k3-isogeny}
If two projective K3 surfaces are $\LL$-equivalent, then their rational second cohomology spaces are Hodge isometric. Their rational Chow motives are isomorphic as Frobenius algebra objects.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:k3type-normalization} gives a rational Hodge isometry of the transcendental spaces. Both full second cohomology lattices are isometric to the K3 lattice. Witt cancellation therefore gives an isometry between their rational N\'eron--Severi spaces. Its sum with the transcendental isometry is a rational Hodge isometry on $H^2$. The motivic assertion follows from \cite[Corollary~2]{FuVial}, using the algebraicity theorem of Buskin \cite{Buskin}.
\end{proof}

\begin{proposition}\label{prop:real-order-criterion}
Suppose that $E$ is totally real. Then $G_R=1$ if and only if $R_p$ contains all factor idempotents of $E\otimes\QQ_p$ at every odd prime and
$$
\sqrt{2O_2}\subseteq R_2.
$$
Consequently, a projective K3 surface with such an endomorphism order is derived equivalent to all its projective K3 $\LL$-partners.
\end{proposition}
\begin{proof}
Here $\dagger$ is the identity. The global norm-one units are $\{\pm1\}$ and have trivial image in every $C_p$. At an odd prime the norm-one units are the independent signs in the field factors of $E_p$. Since $2$ is invertible, all signs belong to $R_p$ if and only if all factor idempotents belong to $R_p$.

At two, $C_2$ is the subgroup of elements of order dividing two in the finite abelian group $O_2^\times/R_2^\times$. Suppose this subgroup is trivial. Choose $k\ge2$ with $2^kO_2\subseteq R_2$. For every $x\in O_2$, the square of $1+2^{k-1}x$ belongs to $1+2^kO_2\subseteq R_2^\times$. Triviality of $C_2$ implies $1+2^{k-1}x\in R_2^\times$. Descending on $k$ gives $2O_2\subseteq R_2$.

Set $A=O_2/2O_2$, $B=R_2/2O_2$ and $J=\operatorname{rad}(A)$. The quotient $A^\times/B^\times$ has odd order if and only if the Sylow $2$-subgroup $1+J$ of $A^\times$ is contained in $B^\times$. This is equivalent to $J\subseteq B$, or to $\sqrt{2O_2}\subseteq R_2$. Conversely, this containment implies $2O_2\subseteq R_2$ and makes the unit quotient odd, so $C_2=1$. The last assertion follows from Corollary~\ref{cor:k3-derived}.
\end{proof}

\subsection{The classes detected by the integral form}\label{subsec:exactness}

Fix a projective K3 surface $S$. In this subsection put $T=T_S(1)$ and $V=T_{\QQ}$; the Tate twist changes neither the endomorphism order nor the underlying lattice. Retain $R$, $E$, $O$ and $\dagger$, and put $F=E^{\dagger=1}$. For a tuple $\gamma=(\gamma_p)\in\prod_pO_p^\times$, with $\gamma_p=1$ for almost all $p$, set
\[
T^\gamma=V\cap\prod_p\gamma_pT_p.
\]
This lattice depends only on the classes of $\gamma_p$ in $O_p^\times/R_p^\times$.

\begin{definition}\label{def:admissible-conductor}
A class in $\prod_pC_p$ is \emph{admissible for $S$} if it has representatives satisfying
\begin{enumerate}
\item $\gamma_p^\dagger\gamma_p=1$ for every odd prime $p$;
\item $\gamma_2^\dagger\gamma_2\in R_2^\times$ and $b(\gamma_2^\dagger\gamma_2x,x)\in2\ZZ_2$ for every $x\in T_2$;
\item $T^\gamma$ admits a primitive embedding into the K3 lattice.
\end{enumerate}
Let $\mathcal A(S)\subseteq\prod_p C_p$ be the set of admissible classes and put
\[
N(S)=\bigl|\mathcal A(S)/U(O)\bigr|.
\]
\end{definition}

The first two conditions make $T^\gamma$ even, with the signature of $T$ and with the same local isometry class at every odd prime. The definition uses representatives because $R$ need not be stable under $\dagger$. Its resulting lattice and its embedding condition are independent of those representatives. Multiplication by $U(O)$ preserves admissibility, so $N(S)\leq|G_R|$.

\begin{lemma}\label{lem:dyadic-chain}
Let $L\subseteq M$ be full $\ZZ_2$-lattices in a nondegenerate symmetric space $(W,b)$, with $L$ even. Let $\beta$ be an invertible $b$-self-adjoint operator preserving both lattices and topologically nilpotent on $M$, and put $\lambda=1+\beta$. Suppose that $L$ is even for $b(\lambda\,\cdot,\cdot)$ and that an automorphism $\phi$ of $M$ commutes with $\beta$ and satisfies
\[
b(\lambda\phi x,\phi y)=b(x,y).
\]
There is an even lattice $Q$ and an isometry
\[
L[1]\perp Q\simeq L[\lambda]\perp Q,
\]
where $L[d]$ denotes the form $b(d\,\cdot,\cdot)$ on $L$. Each summand of $Q$ has the form $L_i[\beta^i]$ or $L_i[\lambda\beta^i]$, with $L\subseteq L_i\subseteq M$.
\end{lemma}
\begin{proof}
Choose $n\geq1$ such that $\beta^nM\subseteq L\cap2M^\vee$, and put
\[
L_i=L+\beta^{n-i}M,\qquad A_i=L_i[\beta^i],\qquad B_i=L_i[\lambda\beta^i]\quad(0\leq i\leq n).
\]
Then $L_0=L$, $L_n=M$ and $\beta L_{i+1}\subseteq L_i\subseteq L_{i+1}$. The forms $A_i$ are even on $L$: for an even exponent this follows from $b(\beta^{2j}x,x)=b(\beta^jx,\beta^jx)$, and for an odd exponent from
\[
b(\beta^{2j+1}x,x)=b(\lambda\beta^jx,\beta^jx)-b(\beta^jx,\beta^jx).
\]
Every additional term is even because $b(\beta^i\beta^{n-i}m,y)=b(\beta^nm,y)\in2\ZZ_2$ for $m\in M$ and $y\in L_i$. The same argument treats $B_i$, since $\lambda\beta^i=\beta^i+\beta^{i+1}$. These pairings are integral as well: on $L$ this follows from $\beta L\subseteq L$, and the displayed mixed-term calculation treats the added vectors.

On $L_i\oplus L_{i+1}$ the matrices
\[
C=\begin{pmatrix}1&-\beta\\1&1\end{pmatrix},\qquad
C^{-1}=\lambda^{-1}\begin{pmatrix}1&\beta\\-1&1\end{pmatrix}
\]
are integral automorphisms. Indeed, $\beta L_{i+1}\subseteq L_i$ and the series $\lambda^{-1}=\sum_{j\geq0}(-\beta)^j$ preserves every $L_i$. Direct multiplication gives an isometry $C\colon B_i\perp B_{i+1}\simeq A_i\perp A_{i+1}$. Also $\phi\colon A_n\simeq B_n$ is an isometry. Set
\[
Q=A_1\perp B_2\perp A_3\perp B_4\perp\cdots,
\]
ending at index $n$. Apply $C^{-1}$ to indices $0,1$, then $C$ to indices $1,2$, and continue alternately. The final summand is restored by $\phi$ or $\phi^{-1}$, giving the asserted isometry.
\end{proof}

\begin{lemma}\label{lem:global-transcendental-stabilization}
For every admissible $\gamma$ there is an even integral Hodge lattice $Q$ of weight zero and a Hodge isometry
\[
T\perp Q\simeq T^\gamma\perp Q.
\]
The rational Hodge structure of $Q$ is a direct sum of copies of $V$.
\end{lemma}
\begin{proof}
At each odd prime, multiplication by $\gamma_p$ is an isometry. At two, set $A=R_2\cap F_2$. Its semisimple residue ring is a product of finite fields of characteristic two. Squaring is therefore bijective there, so some $s\in A^\times$ satisfies $s^2\gamma_2^\dagger\gamma_2\equiv1\pmod{\operatorname{rad}A}$. Replacing $\gamma_2$ by $\gamma_2s$ leaves its lattice unchanged.

Choose $c\in E^\times$, by weak approximation, such that
\[
cT_2=\gamma_2T_2,\qquad c^\dagger c\equiv\gamma_2^\dagger\gamma_2\pmod{\operatorname{rad}A},\qquad |\sigma(c)|>1
\]
for every complex embedding $\sigma$ of $E$. Put $\lambda=c^\dagger c$ and $\beta=\lambda-1$. Both are totally positive elements of $F$, and $\beta\in\operatorname{rad}A$. It is topologically nilpotent on $M_2=(OT)_2$, because some power of $\operatorname{rad}A$ lies in $2A$. The operator $c^{-1}$ preserves $M_2$ and satisfies the hypotheses of Lemma~\ref{lem:dyadic-chain}. That lemma, followed by multiplication by $c$ on the first summand, gives an even lattice $Q_2$ and an $E_2$-linear isometry
\[
T_2\perp Q_2\simeq T^\gamma_2\perp Q_2.
\]
Its matrix and inverse have entries in $O_2$. If $\gamma_2^\dagger\gamma_2=1$, use multiplication by $\gamma_2$ directly and take $Q_2=0$.

Write the summands of $Q_2$ as lattices in $V_2$ with forms $b(d_i\,\cdot,\cdot)$, where $d_i\in F^\times$ is $\beta^i$ or $\lambda\beta^i$. Patch each to a global lattice $Q_i\subset V$ by choosing, at every odd prime, a suitable integer multiple of $(OT)_p$. A single sufficiently divisible odd integer makes every such form even at all odd primes. This gives an even Hodge lattice $Q=\mathop{\perp}_iQ_i$ and coefficient form $\psi=\langle1,d_1,\ldots,d_n\rangle$ over $E$, hermitian for $\dagger$. We have local unitary matrices $g_p$ carrying $(T\perp Q)_p$ onto $(T^\gamma\perp Q)_p$. They lie in $\operatorname{GL}_{n+1}(O_p)$ and are $\operatorname{diag}(\gamma_p,1,\ldots,1)$ at odd primes.

Suppose first that $E$ is CM. Add the coefficient $-1$ and an $O$-stable even lattice in its copy of $V$. Extend $g_p$ on this coordinate by $(\det g_p)^{-1}$. The extended matrix preserves the added lattice and belongs to $\operatorname{SU}(\psi\perp\langle-1\rangle)$. This simply connected, absolutely almost simple group is isotropic, since the coefficient form contains $\langle1,-1\rangle$.

Suppose that $E$ is totally real. Add coefficients $1,-1,1,h$, with $h\in E^\times$ totally positive, and choose $O$-stable even lattices on them. First extend each $g_p$ on the first added coordinate by $\det g_p$, making its determinant one. At every odd place its spinor norm is one: the original matrix and the correction are products of reflections in vectors of coefficient norm one. Choose $h$ by weak approximation to represent the resulting spinor norm at every place above two. At those places negate the final two added coordinates. Their product of reflection norms is $h$, so this makes the spinor norm trivial. The local matrices lift to the spin group of the extended coefficient form. Its dimension is at least five and it contains a hyperbolic plane, so the spin group is simply connected, absolutely almost simple and isotropic.

In either case, strong approximation away from the archimedean places applies \cite[Theorem~7.12]{PlatonovRapinchuk}. The conditions that a matrix carry one specified lattice onto the other are open. At almost all places they contain the standard integral subgroup. A rational group element therefore satisfies all of them simultaneously. Its action is an $E$-linear Hodge isometry $T\perp Q\simeq T^\gamma\perp Q$, with the added summands included in $Q$.
\end{proof}

\begin{lemma}\label{lem:perfect-completion}
Let $S_1,S_2$ be projective K3 surfaces. If their weight-zero transcendental lattices become Hodge isometric after adding a common even Hodge lattice $Q$, then there is a common perfect symmetric Hodge form $P$ with
\[
H^2(S_1,\ZZ)(1)\perp P\simeq H^2(S_2,\ZZ)(1)\perp P.
\]
\end{lemma}
\begin{proof}
Let $Q^-$ be the underlying lattice of $Q$ with its form negated and with Hodge type $(0,0)$. Gluing $Q\perp Q^-$ along the diagonal of their discriminant groups gives an even unimodular Hodge lattice $P_0$; both summands are primitive \cite[Proposition~1.6.1]{Nikulin}. In $H^2(S_i,\ZZ)(1)\perp P_0$, the primitive lattice $T_{S_i}(1)\perp Q$ has Tate orthogonal complement
\[
N_i=\NS(S_i)(1)\perp Q^-.
\]
The given Hodge isometry identifies the discriminant forms of the two transcendental sums, and hence prescribes an isometry between those of $N_1$ and $N_2$. These complements have the same signature. Add $U^k$, with Tate Hodge structure, to both. For $k$ sufficiently large they are indefinite and have rank at least two greater than the length of their discriminant groups. Nikulin's theorem gives an isometry $N_1\perp U^k\simeq N_2\perp U^k$ inducing the prescribed discriminant isometry \cite[Theorem~1.14.2]{Nikulin}. It is a Hodge isometry because the complements are Tate. Gluing it to the original isometry proves the assertion with $P=P_0\perp U^k$.
\end{proof}

\begin{theorem}\label{thm:exact-stable-form}
For every admissible class $\gamma$ there is a projective K3 surface $S_\gamma$ with $T_{S_\gamma}(1)\simeq T^\gamma$. Its derived-equivalence class depends only on the image of $\gamma$ in $\mathcal A(S)/U(O)$, and distinct images give distinct derived-equivalence classes.

For a projective K3 surface $S'$, the following conditions are equivalent:
\begin{enumerate}
\item $\nu([S'])=\nu([S])$;
\item $H^2(S',\ZZ)(1)$ and $H^2(S,\ZZ)(1)$ become Hodge isometric after adding a common perfect symmetric Hodge form;
\item $S'$ is derived equivalent to $S_\gamma$ for an admissible $\gamma$.
\end{enumerate}
Consequently, this realization class contains exactly $N(S)$ derived-equivalence classes. If the conductor of $R$ is odd, then $N(S)=|G_R|$.
\end{theorem}
\begin{proof}
An admissible $T^\gamma$ is even of signature $(2,20-\rho(S))$ and embeds primitively into the K3 lattice. The inherited period and surjectivity of the K3 period map produce a K3 surface with this transcendental Hodge lattice \cite[Chapter~6]{HuybrechtsK3}. There are no additional rational Tate vectors in its transcendental space, because $V$ is simple and non-Tate. The orthogonal complement has signature $(1,\rho(S)-1)$, so the surface is projective.

A Hodge isometry $T^\gamma\simeq T^{\gamma'}$ is multiplication by $u\in E^\times$ with $u^\dagger u=1$. Taking $O$-spans forces $uO=O$, and the local equalities then say exactly that $\gamma$ and $\gamma'$ differ by the image of $u\in U(O)$. Derived Torelli proves the classification assertion.

Lemmas~\ref{lem:global-transcendental-stabilization} and~\ref{lem:perfect-completion} show that each $S_\gamma$ satisfies (2). The same remains true for every derived partner of $S_\gamma$, by Lemma~\ref{lem:perfect-completion} with $Q=0$. Since the total-even form of a K3 surface is its middle form plus one fixed Tate hyperbolic plane, conditions (1) and (2) are equivalent. Conversely, (2) implies by Propositions~\ref{prop:normalization} and~\ref{prop:conductor-count} that, after a rational Hodge isometry, $T_{S'}(1)=T^\gamma$ with representatives satisfying the first two conditions of Definition~\ref{def:admissible-conductor}. Its primitive embedding is supplied by $H^2(S',\ZZ)$, proving (3).

If $R_2=O_2$, every class in $\prod_pC_p$ has a representative with $\gamma_2=1$. Then $T^\gamma$ is locally isometric to $T$ at every prime, so its discriminant form is isometric to that of $T$. Glue it to $\NS(S)$ using the original discriminant anti-isometry. The result is an even unimodular lattice of signature $(3,19)$, hence the K3 lattice. Thus every class is admissible, proving $N(S)=|G_R|$.
\end{proof}

\begin{corollary}\label{cor:exact-realization-bound}
For a projective K3 surface $S$, its Lefschetz partners belong to at most $N(S)$ derived-equivalence classes. If the conductor is odd, the bound $|G_R|$ is exactly the number of derived-equivalence classes with the same integral Poincar\'e-form realization as $S$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:form-realization} and Theorem~\ref{thm:exact-stable-form}.
\end{proof}

\subsection{Explicit conductor groups}\label{subsec:conductor-calculations}

\begin{proposition}\label{prop:cm-conductor-formula}
Let $E/F$ be a CM extension, let $O=\OO_E$, and let
\[
R=\OO_F+\mathfrak aO
\]
for a nonzero ideal $\mathfrak a$ of $\OO_F$. For $v^{a_v}\Vert\mathfrak a$, let $q_v$ be the residue cardinality and put $\chi_v=1,-1,0$ according as $v$ splits, is inert, or ramifies in $E$. Define
\[
\epsilon_v=\begin{cases}2,&v\nmid2\text{ and }\chi_v\neq0,\\1,&\text{otherwise}.
\end{cases}
\]
Then
\begin{equation}\label{eq:cm-conductor-formula}
|G_R|=\frac{|\mu(E)\cap R|}{|\mu(E)|}
\prod_{v\mid\mathfrak a}\frac{q_v^{a_v-1}(q_v-\chi_v)}{\epsilon_v},
\end{equation}
where $\mu(E)$ is the group of roots of unity in $E$.
\end{proposition}
\begin{proof}
Since $R$ contains $\OO_F$, its local factors are $D+\pi^aC$, where $D=\OO_{F_v}$, $C=O\otimes_{\OO_F}D$ and $\pi$ is a uniformizer of $D$. The quotient $C/D$ is free of rank one, and the conductor is $\pi^aC$. Counting units modulo this ideal gives
\[
|C^\times/(D+\pi^aC)^\times|=q^{a-1}(q-\chi).
\]
For example, the numbers of units in $C/\pi^aC$ are $q^{2a-2}(q-1)^2$, $q^{2a-2}(q^2-1)$ and $q^{2a-1}(q-1)$ in the split, inert and ramified cases, respectively; divide by $q^{a-1}(q-1)$.

At an odd place, norms of units of the proper order are squares in $D^\times$: their residues are squares, so Hensel's lemma applies. Conversely, every square is the norm of a scalar unit. A unit of $C$ therefore has a norm-one representative modulo the order units exactly when its norm is a square in $D^\times$. The norm on units is onto in the split and unramified quadratic cases, so this condition cuts the quotient size in half. In the ramified odd case every unit norm has square residue, so every class satisfies it.

At a dyadic place, the norm of every $C$-unit lies in $D^\times\subset R_v^\times$. Thus the group appearing in $C_2$ is the entire unit quotient. This gives the product in \eqref{eq:cm-conductor-formula}. Finally $U(O)=\mu(E)$, since all conjugates of a norm-one integral unit have absolute value one. The kernel of its action on the product is $\mu(E)\cap R$, proving the formula.
\end{proof}

\begin{corollary}\label{cor:quadratic-order-list}
Let $E$ be imaginary quadratic and $R=\ZZ+fO$ with $f>1$. Then $G_R=1$ exactly in the following cases:
\begin{enumerate}
\item $E=\QQ(i)$ and $f\in\{2,3,5\}$;
\item $E=\QQ(\sqrt{-3})$ and $f\in\{2,3,5,7\}$;
\item $E$ is neither exceptional field and $f$ is a nonempty squarefree product of primes in $\{2,3\}$ which split in $E$.
\end{enumerate}
Every projective K3 surface with one of these exact endomorphism orders is derived equivalent to each of its projective K3 Lefschetz partners.
\end{corollary}
\begin{proof}
A proper imaginary quadratic order contains only the roots of unity $\pm1$. Thus \eqref{eq:cm-conductor-formula} is $2\prod_{p\mid f}h_p/|\mu(E)|$, with $h_p=p^{a_p-1}(p-\chi_p)/\epsilon_p$. For $\QQ(i)$ the product must equal two, giving $f=2,3,5$. For $\QQ(\sqrt{-3})$ it must equal three, giving $f=2,3,5,7$. In every other field each local factor must be one. This occurs precisely at exponent one for a split dyadic prime or a split prime three. The geometric assertion follows from Corollary~\ref{cor:k3-derived} and Proposition~\ref{prop:conductor-count}.
\end{proof}

\begin{proposition}\label{prop:cm-order-realization}
Every order $R$ in a CM field $E$ of degree at most ten occurs as $\End_{\HS}(T_S)$ for infinitely many projective K3 surfaces with distinct transcendental discriminants. These surfaces may be chosen with $\rk T_S=[E:\QQ]$.
\end{proposition}
\begin{proof}
Write $[E:\QQ]=2d$ and choose a complex embedding $\sigma$ of $E$. On the rational vector space $E$, give the $\sigma$-eigenspace Hodge type $(2,0)$, its conjugate type $(0,2)$, and all remaining eigenspaces type $(1,1)$. Choose $a\in E^+$ positive at the real place below $\sigma$ and negative at all the other real places. After multiplication by a positive integer, the form
\[
b(x,y)=\operatorname{Tr}_{E/\QQ}(ax\bar y)
\]
is even integral on $R$. It has signature $(2,2d-2)$, is positive on the period plane, and is negative on its real orthogonal complement. This Hodge structure is therefore polarizable. No nonzero rational vector has type $(1,1)$, since its $\sigma$-coordinate cannot vanish. Semisimplicity makes the Hodge structure simple. Its endomorphism algebra contains $E$ and, by Zarhin's theorem and the dimension count, equals $E$. Its integral endomorphism order is exactly $R$, because $cR\subseteq R$ implies $c=c\cdot1\in R$.

The discriminant group of this even lattice needs at most $2d$ generators. Since $2d\leq10$, its complementary rank in the K3 lattice is at least $2d+2$, and the signature inequalities are strict. Nikulin's primitive-embedding theorem applies \cite[Theorem~1.14.4]{Nikulin}. The period map then realizes it as the transcendental lattice of a projective K3 surface. Replacing $b$ by $kb$ for positive integers $k$ leaves the Hodge endomorphism order unchanged and multiplies the discriminant by $k^{2d}$.
\end{proof}

\begin{example}\label{ex:proper-quadratic-orders}
All the orders in Corollary~\ref{cor:quadratic-order-list} occur on infinitely many singular K3 surfaces. Here ``singular'' means Picard number twenty. On $R=\ZZ+fO$ use the oriented positive-definite lattice with pairing $k\operatorname{Tr}_{E/\QQ}(x\bar y)$. The classification of Shioda and Inose realizes every such oriented even binary lattice \cite{ShiodaInose}. For these surfaces a projective K3 Lefschetz partner is in fact isomorphic to the original surface, since derived-equivalent singular K3 surfaces have the same oriented transcendental lattice. For instance, $E=\QQ(\sqrt{-2})$ and $f=3$ give the Gram matrices $\operatorname{diag}(2k,36k)$, $k\geq1$.
\end{example}

\begin{proposition}\label{prop:inert-dyadic-formula}
Let $E$ be a CM field of degree $2d$ in which two is inert. Let $O(e)\subset O_2$ be the unramified subring of degree $e$, where $e$ is a proper divisor of $2d$. Suppose that $R$ is maximal at every odd prime and
\[
R_2=O(e)+2^aO_2,\qquad a\geq1.
\]
Put $g=\gcd(d,e)$ and $w=|\mu(E)|/2$. Then
\begin{equation}\label{eq:inert-dyadic-formula}
|G_R|=
\frac{(2^d+1)(2^g-1)\gcd(w,2^e-1)}{(2^e-1)w}
\,2^{(d+g-e)(a-1)}.
\end{equation}
\end{proposition}
\begin{proof}
The involution on $O_2$ is the $d$-th power of Frobenius. Its fixed ring meets $O(e)$ in $O(g)$; the same holds modulo $2^a$ by Teichm\"uller expansion. Consequently, $D_2$ modulo $2^a$ is the inverse image of $(O(g)/2^a)^\times$ under the norm to $(O(d)/2^a)^\times$. This norm is onto: use the finite-field norm on residues and the surjective residue trace on successive principal-unit quotients. Its kernel has size $(2^d+1)2^{d(a-1)}$. Dividing the inverse-image size by $|(O(e)/2^a)^\times|$ gives
\[
|C_2|=\frac{(2^d+1)(2^g-1)}{2^e-1}\,2^{(d+g-e)(a-1)}.
\]
An unramified dyadic field contains no fourth root of unity, so $w$ is odd and $\mu(E)=\{\pm1\}\times\mu_w$. The odd-order roots are Teichm\"uller units. Their intersection with $R_2^\times$ has order $\gcd(w,2^e-1)$, while $-1\in R$. Dividing by the global image proves the formula.
\end{proof}

\begin{example}\label{ex:inert-nonmaximal-orders}
For $E=\QQ(\zeta_{11})$ and $e=2$, formula \eqref{eq:inert-dyadic-formula} gives $|G_R|=2^{4(a-1)}$. In particular, at $a=1$ this is a proper order with $G_R=1$. Proposition~\ref{prop:cm-order-realization} realizes this order on infinitely many K3 surfaces of Picard number twelve. Every projective K3 Lefschetz partner of any of these surfaces is derived equivalent to it. The analogous arithmetic calculation for $E=\QQ(\zeta_{13})$ and $e=4$ also gives $|G_R|=2^{4(a-1)}$.
\end{example}

\subsection{The rational Beauville form}\label{subsec:hyperkahler-rational}

Let $X$ be a projective irreducible holomorphic symplectic manifold of dimension $2n$. Write
$$
H_X=H^2(X,\ZZ),\qquad N_X=\NS(X),\qquad T_X=N_X^\perp,
$$
where orthogonality is taken for the primitive Beauville--Bogomolov form $q_X$, with $q_X(\sigma,\bar\sigma)>0$. We use the normalization
$$
\int_X z^{2n}=c_Xq_X(z)^n
$$
for the Fujiki constant. Put $V_X=T_{X,\QQ}(1)$ and $E=\End_{\HS}(V_X)$. By Zarhin's theorem, $E$ is totally real or CM, and the adjoint $\dagger$ is respectively the identity or complex conjugation \cite{Zarhin}. For a weight-zero Hodge structure $W$, set
$$
\ell(W)=\max\{|p|:W^{p,-p}\ne0\}.
$$

\begin{lemma}\label{lem:higher-top-types}
The cup-product subspace
$$
\operatorname{Sym}^n\bigl(H^2(X,\QQ)(1)\bigr)\subset H^{2n}(X,\QQ)(n)
$$
has a rational Hodge complement of level at most $n-2$. For every $j\ge1$, there is a self-dual simple constituent $W_j\subset\operatorname{Sym}^j_{\QQ}V_X$, of level $j$ and endomorphism field $E$, with the same adjoint involution. The complete $W_n$-isotypic part of middle cohomology has coefficient rank one over $E$. For $n\ge2$, the complete $W_{n-1}$-isotypic part has coefficient space $N_{X,\QQ}(1)\otimes_{\QQ}E$.

Suppose that $V_X\simeq V_Y$ is a Hodge-object identification, that $c_X=c_Y$, and that $q_Y(x,y)=q_X(Ax,y)$ on the identified transcendental space, with $A^\dagger=A\in E^\times$. The coefficient-form ratios on the two indicated isotypes are $A^n$ and the comparison of $A^{n-1}q_{N_Y}$ with $q_{N_X}$, respectively.
\end{lemma}

\begin{proof}
Verbitsky's theorem gives injectivity of the displayed cup-product map \cite[Theorem~2.15]{GKLR}. The bundle isomorphism
$$
\sigma^{n-1}\wedge-\colon\Omega_X^1\longrightarrow\Omega_X^{2n-1}
$$
shows that $H^{2n-1,1}(X)=\sigma^{n-1}H^{1,1}(X)$; also $H^{2n,0}(X)=\CC\sigma^n$. Their conjugates are cup products as well. Semisimplicity therefore gives a complement with the stated level bound.

If $E$ is totally real, write $q_X|_{V_X}=\Tr_{E/\QQ}\Phi$ for an $E$-quadratic form $\Phi$. Over a splitting field, take the degree-$j$ harmonic symmetric representation in each embedding of $E$ and descend their sum. Zarhin's description of the Hodge group identifies these with the standard harmonic representations of the corresponding orthogonal factors. They are absolutely irreducible, and descent gives a simple rational Hodge structure with commutant $E$. In the CM case, use the degree-$j$ symmetric powers in one embedding and their duals in the conjugate embedding; the corresponding unitary factors give the same conclusions. The induced forms give the asserted adjoints.

The constituent $W_n$ requires $n$ transcendental factors and occurs once. To obtain $W_{n-1}$ in total symmetric degree $n$, one must use $n-1$ transcendental factors and one Tate factor. In the orthogonal case, contraction changes the harmonic degree by two. In the unitary case, a contraction removes one factor together with its dual. Thus one further transcendental factor cannot produce $W_{n-1}$. The complement cannot contribute either constituent by its level bound.

Polarizing the Fujiki identity expresses the middle pairing as a sum of products of Beauville pairings. Internal contractions vanish on harmonic tensors and on the pure unitary tensors just described. The surviving cross-contractions give a common nonzero scalar times the tensor form, together with the N\'eron--Severi pairing for $W_{n-1}$. Since the Fujiki constants agree, these scalars agree for $X$ and $Y$. The two ratios follow.
\end{proof}

\begin{lemma}\label{lem:higher-mixed-types}
Suppose that $E$ is totally real of degree $e$ and $n\ge2$ is even. If the rational middle Poincar\'e forms of $X$ and $Y$ are stably Hodge isometric, then, with $A$ as above and $a=N_{E/\QQ}(A)$,
$$
aA^{(n-1)(e-1)-1}\in E^{\times2}.
$$
\end{lemma}

\begin{proof}
The assertion is immediate for $e=1$. Write $E\otimes_{\QQ}E=E\times B$, where the first factor is given by multiplication. For $n\ge4$, consider the representations
$$
\operatorname{Harm}^{n-1}(V_\sigma)\otimes V_\tau,\qquad \sigma\ne\tau.
$$
They are pairwise distinct absolutely irreducible representations of the orthogonal factors. Their Galois orbits have coefficient fields equal to the factors of $B$, and their adjoints are the identity. Each has minimal tensor degree $n$, occurs once in the cup subspace, and has level $n-1$; hence none occurs in its complement. Restrict the stable middle isometry to each isotypic component and take the determinant of its coefficient form, as in Proposition~\ref{prop:normalization}. This gives
$$
(A^{n-1}\otimes A)|_B\in B^{\times2}.
$$
For $n=2$, the pairs are unordered. The coefficient algebra is the subalgebra of $B$ fixed by interchange of the factors. The same determinant argument gives a square there, hence a square in $B$.

Take the norm from the finite \mbox{$E$-algebra} $B$, using its first factor. The resulting element is
$$
A^{(n-1)(e-1)}\frac{N_{E/\QQ}(A)}{A},
$$
which proves the claim.
\end{proof}

\begin{theorem}\label{thm:hyperkahler-rational}
Let $X$ and $Y$ be $\LL$-equivalent projective irreducible holomorphic symplectic manifolds of dimension $2n$, with equal Fujiki constants. Their rational transcendental Hodge lattices are isometric if $n$ is odd. If $n$ is even, the same conclusion holds provided their common second Betti number is odd and $H_X,H_Y$ have equal discriminants.

In particular, the conclusion holds for pairs in each fixed deformation type among $K3^{[n]}$, generalized Kummer, $\mathrm{OG}6$ and $\mathrm{OG}10$. For such pairs the full rational second cohomology spaces are Hodge isometric. In $K3^{[n]}$-type the latter isometry is induced by an algebraic correspondence.
\end{theorem}

\begin{proof}
The split realization \eqref{eq:split-hodge} gives a rational Hodge-object isomorphism $T_{X,\QQ}\simeq T_{Y,\QQ}$. Use it to identify the spaces, and write $A=q_X^{-1}q_Y\in(E^{\dagger=1})^\times$. Corollary~\ref{cor:middle-stable} gives stable equality of the rational middle forms.

If $n$ is odd, the coefficient line of $W_n$ in Lemma~\ref{lem:higher-top-types} gives
$$
A^n=u^\dagger u\qquad\text{for some }u\in E^\times.
$$
The quotient of $(E^{\dagger=1})^\times$ by adjoint norms has exponent two. Thus $A$ itself is an adjoint norm, and multiplication by a suitable scalar corrects the original Hodge identification to an isometry.

Now let $n$ be even and put $b=b_2(X)=b_2(Y)$. The finite group
$$
H/(H\cap H_{\QQ}^{\mathrm{Tate}}\;\oplus\;H\cap H_{\QQ}^{\mathrm{non\text{-}Tate}})
$$
is additive under direct sums of integral Hodge structures. Its order is therefore invariant under equality in the split Grothendieck group. In degree two, it is $g_X=|H_X/(N_X\oplus T_X)|$. Hence $g_X=g_Y$. The lattice identity
$$
|\operatorname{disc}H_X|=
\frac{|\operatorname{disc}N_X|\,|\operatorname{disc}T_X|}{g_X^2}
$$
will compare the algebraic determinants.

First suppose that $E$ is totally real. Put $e=[E:\QQ]$, $t=\dim_E T_{X,\QQ}$, $\rho=b-et$ and $a=N_{E/\QQ}(A)$. In $\QQ^\times/\QQ^{\times2}$, equality of the full discriminants gives
$$
\frac{\det q_{N_Y}}{\det q_{N_X}}=a^{-t}.
$$
The determinant comparison on the complete $W_{n-1}$-isotype gives
$$
A^{(n-1)\rho}a^{-t}\in E^{\times2}.
$$
Multiply this by the $t$-th power of Lemma~\ref{lem:higher-mixed-types}. We obtain
$$
A^{(n-1)b-nt}\in E^{\times2}.
$$
The exponent is odd because $n$ is even and $b$ is odd. Consequently $A$ is a square.

If $E$ is CM, put $F=E^{\dagger=1}$, $t=\dim_E T_{X,\QQ}$ and $a=N_{F/\QQ}(A)$. The transcendental rank is even, so $\rho$ is odd. The same determinant computation gives
$$
A^{(n-1)\rho}a^{-2t}\in N_{E/F}(E^\times).
$$
The rational factor $a^{-2t}$ is a norm and $(n-1)\rho$ is odd. Thus $A$ is a norm here as well.

For $K3^{[n]}$ and generalized Kummer type, $b_2$ is odd and the lattice and Fujiki constant are deformation invariants. For $\mathrm{OG}6$ and $\mathrm{OG}10$, the half-dimension is odd; the same invariance applies \cite{RapagnettaBBF,RapagnettaOG6}. Within any one of these types, Witt cancellation in the common rational second-cohomology lattice identifies the two N\'eron--Severi spaces. Adding this to the transcendental isometry gives the full Hodge isometry. Its algebraicity in $K3^{[n]}$-type is Markman's theorem \cite[Theorem~1.1]{MarkmanIsogenies}.
\end{proof}

\subsection{Integral normalization with real multiplication}\label{subsec:hyperkahler-integral}

For a finite abelian group $A$, let $\ell_p(A)$ denote the minimal number of generators of its $p$-primary part. Write $A_H=H^\vee/H$ for the discriminant group of a nondegenerate integral lattice $H$.

\begin{lemma}\label{lem:scalar-generator-bound}
Let $L$ be a full lattice in an $E$-space of dimension $t$, with scalar multiplier order $R$, and put $O=\OO_E$. If $c\in E\otimes\QQ_p$ is invertible and
$$
\ell_p\bigl((L_p+c^2L_p)/L_p\bigr)<t,
$$
then $c\in O_p$. If the analogous inequality holds for $c^{-1}$ and $cL_p$, then $c\in O_p^\times$.
\end{lemma}

\begin{proof}
Tensor the first quotient with $O_p$ over $R_p$. It surjects onto
$$
(O_pL_p+c^2O_pL_p)/O_pL_p.
$$
A set of fewer than $t$ generators of the original abelian $p$-group gives fewer than $t$ generators of this $O_p$-module. On every discrete valuation ring factor of $O_p$, however, $O_pL_p$ is free of rank $t$. A negative valuation of $c$ would make the displayed quotient a direct sum of $t$ nonzero cyclic modules, a contradiction. The inverse inequality rules out positive valuations.
\end{proof}

\begin{theorem}\label{thm:hyperkahler-real-normalization}
Let $X\sim_{\LL}Y$ be projective irreducible holomorphic symplectic manifolds whose rational transcendental lattices are Hodge isometric. Suppose that $E=\End_{\HS}(T_{X,\QQ})$ is totally real, and put $t=\dim_E T_{X,\QQ}$. Assume
$$
\ell_p(A_{H_X})<t,\qquad \ell_p(A_{H_Y})<t
\quad\text{for every prime }p.
$$
Then a rational Hodge isometry identifies $OT_X$ and $OT_Y$, their multiplier orders agree, and in this identification
$$
T_Y=PT_X,\qquad PO=O,\qquad \mathfrak f\subseteq P\subseteq O,
$$
for an invertible fractional $R$-ideal $P$, where $R=\End_{\HS}(T_X)$ and $\mathfrak f=(R:O)$. The number of possible integral transcendental Hodge-isometry classes is at most
$$
\left|(O/\mathfrak f)^\times/(R/\mathfrak f)^\times\right|.
$$
In particular, $R=O$ implies $T_X\simeq T_Y$ integrally and Hodge isometrically.

These conclusions hold for every same-type pair in the four standard deformation types whenever the endomorphism field is totally real.
\end{theorem}

\begin{proof}
Identify the rational spaces by an isometry. Lemma~\ref{lem:completed-cancel}, applied to degree two, gives completed Hodge-object isomorphisms $F_p\colon H_{X,p}\simeq H_{Y,p}$. Their restrictions are scalars, so
$$
T_{Y,p}=c_pT_{X,p},\qquad c_p\in E_p^\times.
$$
Pull back the target Beauville form along $F_p$. Relative to the source form, its operator sends $H_{X,p}$ into $H_{X,p}^\vee$ and restricts to $c_p^2$ on $T_{X,p}$. Primitivity of $T_X$ gives an injection
$$
(T_{X,p}+c_p^2T_{X,p})/T_{X,p}
\lhook\joinrel\longrightarrow H_{X,p}^\vee/H_{X,p}.
$$
Apply the same argument to $F_p^{-1}$. Lemma~\ref{lem:scalar-generator-bound} implies $c_p\in O_p^\times$ at every prime. Hence the maximal-order spans agree.

Commutativity gives equality of the two multiplier orders. As in Proposition~\ref{prop:normalization}, $P=\Hom_{\HS}(T_X,T_Y)$ is locally $c_pR_p$, is invertible, and satisfies the displayed containments. Normalized ideals are parametrized by the local cosets $O_p^\times/R_p^\times$, whose product is the stated conductor quotient. A rational Hodge isometry of the common real transcendental space is multiplication by $u\in E$ with $u^2=1$, hence by $\pm1$; both preserve every lattice. This gives the bound and the maximal-order conclusion.

For a totally real endomorphism field, Zarhin's theorem gives $t\ge3$. The degree-two discriminant groups are cyclic in $K3^{[n]}$ and generalized Kummer type, $(\ZZ/2)^2$ in $\mathrm{OG}6$, and $\ZZ/3$ in $\mathrm{OG}10$ \cite{MarkmanSurvey,RapagnettaBBF,RapagnettaOG6}. Thus their lengths are smaller than $t$. Theorem~\ref{thm:hyperkahler-rational} supplies the rational isometry.
\end{proof}

\subsection{Derived equivalence for Hilbert-scheme partners}\label{subsec:hyperkahler-derived}

Let $X$ have $K3^{[n]}$-type, with $n\ge2$. Markman's extended lattice is a primitive embedding
$$
H_X=v_X^\perp\subset\widetilde\Lambda_X,
\qquad \widetilde\Lambda_X\simeq U^{\oplus4}\oplus E_8(-1)^{\oplus2},
\qquad v_X^2=2n-2,
$$
with $v_X$ algebraic \cite[\S9]{MarkmanSurvey}. Define
$$
B_X=T_X^\perp\subset\widetilde\Lambda_X,
\qquad \delta_X=\operatorname{div}_{B_X}(v_X),
\qquad P_X=\operatorname{pr}_{T_{X,\QQ}}H_X\subset T_X^\vee.
$$
The integer $\delta_X$ is the coarseness used in \cite{MeinsmaCounterexamples}.

\begin{lemma}\label{lem:hyperkahler-projection}
One has
$$
T_X^\vee/P_X\simeq\ZZ/\delta_X,
\qquad
|H_X/(N_X\oplus T_X)|=|\operatorname{disc}T_X|/\delta_X.
$$
Consequently, $\LL$-equivalent $K3^{[n]}$-type varieties with equal transcendental discriminants have the same coarseness.
\end{lemma}

\begin{proof}
Unimodularity and primitivity make the projection $\widetilde\Lambda_X\to T_X^\vee$ surjective with kernel $B_X$. Pairing with the primitive vector $v_X$ gives $\widetilde\Lambda_X/H_X\simeq\ZZ$, and the image of $B_X$ is $\delta_X\ZZ$. Therefore
$$
T_X^\vee/P_X\simeq\widetilde\Lambda_X/(B_X+H_X)\simeq\ZZ/\delta_X.
$$
Projection also identifies $H_X/(N_X\oplus T_X)$ with $P_X/T_X$, proving the second formula. The last assertion follows from the split invariance of the gluing order used in Theorem~\ref{thm:hyperkahler-rational}.
\end{proof}

\begin{proposition}\label{prop:hilbert-derived-criterion}
Let $S$ be a projective K3 surface and let $X$ have $K3^{[n]}$-type. Then
$$
D^b(X)\simeq D^b(S^{[n]})
\quad\Longleftrightarrow\quad
T_X\simeq T_S\ \text{integrally and Hodge isometrically},\quad \delta_X\mid n.
$$
\end{proposition}

\begin{proof}
We first record the part of the integral derived invariant needed for necessity. Put $q=2n-2$ and $h=n-1$. Choose an integral isotropic $w\in\widetilde\Lambda_X$ with $(w,v_X)=-1$, and set $d=qw+v_X\in H_X$. Such a choice exists in the extended unimodular lattice; it is also Zhang's distinguished class \cite[Lemma~2.2]{ZhangTwisted}. If $t_w=\operatorname{pr}_{T_{X,\QQ}}w$, the preceding proof shows that its class generates $T_X^\vee/P_X$, of order $\delta_X$.

Beckmann's integral extended Hodge lattice is the $d/2$-shift of $H_X\oplus U$. Its transcendental part is exactly $T_X$, and its projection to $T_{X,\QQ}$ is
$$
P_X+h\ZZ t_w
$$
\cite[Definition~5.2 and Lemma~5.7]{Beckmann}. Thus the index of this projection in $T_X^\vee$ is $\gcd(\delta_X,h)$. A derived equivalence preserves this lattice and its transcendental sublattice \cite[Theorem~9.2 and Corollary~9.3]{Beckmann}. For $S^{[n]}$, the algebraic Mukai plane pairs to one with $(1,0,1-n)$, so $\delta_{S^{[n]}}=1$. Necessity follows: $T_X\simeq T_S$ and $\gcd(\delta_X,n-1)=1$. Since $\delta_X\mid2n-2$, the latter condition is equivalent to $\delta_X\mid n$.

Conversely, a Hodge isometry $T_X\simeq T_S$ identifies $X$ birationally with a moduli space $M_v(S)$ of stable sheaves \cite[Proposition~4]{Addington}. Under the resulting extended-lattice identification, $\delta_X$ is the divisibility of $v$ in the algebraic Mukai lattice. The canonical Brauer class $\theta_v$ is represented by $d/q$. Its transcendental projection is $t_w$, so the first formula of Lemma~\ref{lem:hyperkahler-projection} shows that its order is $\delta_X$.

Zhang's moduli-space theorem gives
$$
D^b(M_v(S),n\theta_v)\simeq D^b(S^{[n]})
$$
\cite[Theorem~1.5]{ZhangTwisted}. The assumption $\delta_X\mid n$ makes the twist zero. Birational varieties of $K3^{[n]}$-type are derived equivalent by \cite[Theorem~1.2]{MSYZ}, so the desired untwisted equivalence follows.
\end{proof}

\begin{corollary}\label{cor:real-hilbert-partners}
Let $X\sim_{\LL}Y$ be projective varieties of the same $K3^{[n]}$-type. Suppose that $\End_{\HS}(T_X)$ is the maximal order of a totally real field. If $T_X$ is Hodge isometric to $T_S$ for a projective K3 surface $S$ and $\delta_X\mid n$, then
$$
D^b(X)\simeq D^b(S^{[n]})\simeq D^b(Y).
$$
In particular, every same-type $\LL$-partner of $S^{[n]}$ is derived equivalent to $S^{[n]}$ when $\End_{\HS}(T_S)$ is maximal and totally real. If $S^{[n]}\sim_{\LL}S'^{[n]}$, then $S$ and $S'$ are isogenous; under the same endomorphism hypothesis they are derived equivalent.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:hyperkahler-real-normalization} gives $T_Y\simeq T_X\simeq T_S$, and Lemma~\ref{lem:hyperkahler-projection} gives $\delta_Y=\delta_X$. Apply Proposition~\ref{prop:hilbert-derived-criterion} to both varieties. A Hilbert scheme has $T_{S^{[n]}}=T_S$ and coarseness one. For two Hilbert schemes, Theorem~\ref{thm:hyperkahler-rational} already gives a rational Hodge isometry of the surface transcendental spaces, hence isogeny; the integral assertion follows by derived Torelli.
\end{proof}

\begin{proposition}\label{prop:real-fine-nonmaximal}
Let $X\sim_{\LL}Y$ be of the same $K3^{[n]}$-type with totally real endomorphism field. Suppose $\delta_X=1$, and let $R=\End_{\HS}(T_X)$ and $O=\OO_{R\otimes\QQ}$. If every finite group $O_p^\times/R_p^\times$ has odd order, then $T_X\simeq T_Y$ integrally and Hodge isometrically. If, in addition, $T_X\simeq T_S$ for a projective K3 surface $S$, then both $X$ and $Y$ are derived equivalent to $S^{[n]}$.
\end{proposition}

\begin{proof}
Normalize the maximal-order spans using Theorem~\ref{thm:hyperkahler-real-normalization}, and write $T_{Y,p}=c_pT_{X,p}$ with $c_p\in O_p^\times$. The two transcendental discriminants agree because every $c_p$ is a unit. Hence $\delta_Y=1$ by Lemma~\ref{lem:hyperkahler-projection}, and $P_X=T_X^\vee$, $P_Y=T_Y^\vee$.

The completed degree-two Hodge-object isomorphism also carries the intrinsic projections $P_{X,p}$ onto $P_{Y,p}$. Its restriction is $c_p$, so
$$
c_pT_{X,p}^\vee=T_{Y,p}^\vee=c_p^{-1}T_{X,p}^\vee.
$$
Since the adjoint is the identity, the scalar multiplier order of $T_X^\vee$ is $R$. Thus $c_p^2\in R_p^\times$. Its coset in the odd-order group $O_p^\times/R_p^\times$ is trivial, and $T_{Y,p}=T_{X,p}$ at every prime. The last assertion is Proposition~\ref{prop:hilbert-derived-criterion}.
\end{proof}

\subsection{Polynomial relations and common factors}\label{subsec:polynomial-relations}

Write $K=K_0(\Var_{\CC})[\LL^{-1}]$. For a prime $p$, an isomorphism in the completed Hodge category means an isomorphism after replacing every group of integral Hodge morphisms by its tensor product with $\ZZ_p$.

\begin{theorem}\label{thm:polynomial-hodge-cancellation}
Let $X$ and $Y$ be smooth projective complex varieties, let $Z$ be a nonempty complex variety, and let $P\in\ZZ[z,z^{-1}]$ be nonzero. If
$$
[Z]P(\LL)([X]-[Y])=0\quad\text{in }K,
$$
then $H^k(X,\ZZ)_{\mathrm{free}}$ and $H^k(Y,\ZZ)_{\mathrm{free}}$ are isomorphic in the completed Hodge category for every $k$ and every prime $p$.
\end{theorem}
\begin{proof}
Fix $p$. Take the additive category of finite direct sums of finite free polarizable pure integral Hodge structures, reduce its morphism groups modulo $p$, and take its idempotent completion $\mathcal C_p$. Every endomorphism algebra is finite dimensional over $\mathbb F_p$, so $\mathcal C_p$ is Krull--Schmidt. Its split Grothendieck group $B_p$ is therefore free on the indecomposable objects. Tensor product gives it a ring structure. Tensoring with a Tate object permutes the indecomposables; hence multiplication by a nonzero integer times a Tate class is injective on $B_p$.

The integral blow-up formula and Bittner's presentation give a ring homomorphism
$$
\mu_p\colon K\longrightarrow B_p[t,t^{-1}],\qquad
\mu_p([W])=\sum_k[H^k(W,\ZZ)_{\mathrm{free}}]t^k
$$
for smooth projective $W$. The multiplicative assertion follows from the integral K\"unneth formula modulo torsion. In particular, $\mu_p(\LL)=[\ZZ(-1)]t^2$ is invertible.

Let $d=\dim Z$, and let $a>0$ be the number of its irreducible components of dimension $d$. Compactify and resolve these components. Their complements and the remaining strata have smaller dimension. The coefficient of $t^{2d}$ in $\mu_p([Z])$ is $a[\ZZ(-d)]$, and there are no terms of higher degree. The leading coefficient of $\mu_p([Z]P(\LL))$ is consequently a nonzero integer times a Tate class. It acts injectively on $B_p$.

Compare the highest nonzero coefficient in
$$
\mu_p([Z]P(\LL))\bigl(\mu_p([X])-\mu_p([Y])\bigr)=0.
$$
Injectivity of the leading coefficient gives $\mu_p([X])=\mu_p([Y])$. Krull--Schmidt cancellation identifies the corresponding objects of $\mathcal C_p$ degree by degree. A morphism and its inverse modulo $p$ lift to completed Hodge morphisms; their products are congruent to the identity and hence invertible by a convergent geometric series. This gives the required completed isomorphisms.
\end{proof}

\begin{corollary}\label{cor:polynomial-k3}
Let $S,S'$ be projective K3 surfaces with $\End_{\HS}(T_S)=\ZZ$. If
$$
[Z]P(\LL)([S]-[S'])=0\quad\text{in }K
$$
for a nonempty variety $Z$ and a nonzero Laurent polynomial $P$, then $S$ and $S'$ are derived equivalent. The same conclusion holds if, for some $n\ge1$,
$$
[Z]P(\LL)([S^{[n]}]-[S'^{[n]}])=0\quad\text{in }K.
$$
In the second case their Hilbert schemes are also derived equivalent.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:polynomial-hodge-cancellation} identifies the completed degree-two Hodge structures. It preserves their maximal Tate sublattices, their complementary rational non-Tate subspaces, and the finite quotient by the sum of these two integral sublattices. For a K3 surface, this quotient has order $|\operatorname{disc}T_S|$, since $H^2(S,\ZZ)$ is unimodular. For $S^{[n]}$, the additional algebraic summand $\ZZ\delta$ in $H^2(S^{[n]},\ZZ)$ does not change the quotient. Thus $T_S$ and $T_{S'}$ have equal discriminants in either case.

Their rational Hodge structures are isomorphic and their group of integral Hodge morphisms is free of rank one. Choose a generator $\phi\colon T_S\to T_{S'}$. At every prime a completed isomorphism is a scalar in $\ZZ_p$ times $\phi$. Its determinant is a unit, so $\phi$ is an integral isomorphism at every prime, hence globally. The two pairings differ by a scalar $a\in\QQ^\times$, because the rational endomorphism algebra is $\QQ$. Equality of discriminants gives $|a|=1$, and positivity on the period plane gives $a=1$. Derived Torelli now applies. A derived equivalence of K3 surfaces induces an equivalence of their Hilbert schemes by equivariant external powers and the derived McKay equivalence \cite[Proposition~8]{Ploog}.
\end{proof}

For $x\in K_0(\Var_{\CC})$, let $\sigma_t(x)=\sum_{k\ge0}\sigma^k(x)t^k$ denote the Kapranov symmetric-power series. It satisfies $\sigma_t(x+y)=\sigma_t(x)\sigma_t(y)$ and $\sigma^k([W])=[\operatorname{Sym}^kW]$.

\begin{proposition}\label{prop:polynomial-hilbert-propagation}
Let $x,y\in K_0(\Var_{\CC})$ and $P\in\ZZ[z]$. Suppose $P(\LL)(x-y)=0$, and put
$$
P_{\le n}(z)=\prod_{j=1}^nP(z^j).
$$
Then $P_{\le n}(\LL)(\sigma^k(x)-\sigma^k(y))=0$ for $1\le k\le n$. In particular, for smooth projective surfaces $S,S'$,
$$
P(\LL)([S]-[S'])=0
\quad\Longrightarrow\quad
P_{\le n}(\LL)([S^{[n]}]-[S'^{[n]}])=0.
$$
The corresponding assertions for varieties hold after inverting $\LL$.
\end{proposition}
\begin{proof}
The identity $\sigma_t(\LL x)=\sigma_{\LL t}(x)$ follows from the affine-space calculation in \cite[Lemma~4.4]{Gottsche}. Write $P(z)=\sum_a p_az^a$. The given relation implies
$$
\prod_a\sigma_{\LL^at}(x)^{p_a}
=\prod_a\sigma_{\LL^at}(y)^{p_a}.
$$
The coefficient of $t^k$ on the left is $P(\LL^k)\sigma^k(x)$ plus a polynomial in $\sigma^j(x)$ for $j<k$. This remains true for negative $p_a$, by formal inversion. Subtract the coefficient on the right. Inductively, multiplication by $P_{\le k-1}(\LL)$ kills every lower-degree difference, proving the assertion for $k$.

G\"ottsche's formula gives
$$
[S^{[n]}]=\sum_{\substack{a_1,\ldots,a_n\ge0\\\sum_{j=1}^n j a_j=n}}
\LL^{n-\sum_ja_j}\prod_{j=1}^n[\operatorname{Sym}^{a_j}S]
$$
\cite[Theorem~1.1]{Gottsche}. Expand the difference of the products and apply the first assertion to their factors, whose symmetric degrees are at most $n$.

For a relation between variety classes after localization, clear a power $\LL^r$ and apply the result to $z^rP(z)$. The resulting factor is $\LL^{r n(n+1)/2}P_{\le n}(\LL)$, and its power of $\LL$ is a unit in $K$.
\end{proof}

\subsection{Specialization to number fields}\label{subsec:arithmetic}

The following statement uses the deformation theorem of Rienks \cite[Proposition~8.6]{Rienks}, together with the theorem of the fixed part \cite[Corollaire~4.1.2]{DeligneII} and Hilbert irreducibility. It is independent of the integral comparison above.

\begin{lemma}\label{lem:full_image_specialization}
Let $K$ be a number field, let $S$ be a smooth geometrically integral $K$-variety, and let $X,Y\to S$ be smooth projective morphisms. Suppose that every geometric fibre of $X\to S$ has trivial canonical bundle. There is a finite \'etale surjection $S'\to S$ with $S'$ connected such that, for every closed point $s\in S$ with $S'_s$ connected, a fully faithful Fourier--Mukai functor
$$D^b(X_{\bar s})\longrightarrow D^b(Y_{\bar s})$$
implies the existence of a fully faithful Fourier--Mukai functor
$$D^b(X_{\bar\eta})\longrightarrow D^b(Y_{\bar\eta}).$$
The same implication holds for equivalences. The points $s$ with $S'_s$ connected contain a Zariski dense subset of bounded degree over $K$.
\end{lemma}

\begin{proof}
Put $Z=X\times_S Y$ and write $h\colon Z\to S$. Fix a prime $\ell$ and let $G$ be the compact image of $\pi_1(S)$ on $\bigoplus_i R^{2i}h_*\mathbf Q_\ell(i)$. There is a finite quotient $G\to Q$ such that a closed subgroup surjecting onto $Q$ equals $G$. Indeed, choose an open normal finitely generated pro-$\ell$ subgroup $U\subset G$ and put $Q=G/\Phi(U)$, where $\Phi(U)$ is the Frattini subgroup. If $H\subset G$ surjects onto $Q$, then $H\cap U$ surjects onto $U/\Phi(U)$, hence equals $U$, and therefore $H=G$. Let $S'\to S$ be the connected Galois cover defined by this quotient. This is the usual finite-quotient argument in Hilbert irreducibility for $\ell$-adic representations \cite[\S10.6]{SerreMW}.

If $S'_s$ is connected, the image of $\operatorname{Gal}(\overline{K(s)}/K(s))$ on the indicated cohomology is $G$. Let $P_s$ be a kernel as in the statement. It descends to a finite extension of $K(s)$, so every $\ell$-adic Chern character component of $P_s$ has a finite orbit under $G$. Choose an embedding $\overline{K(s)}\hookrightarrow\mathbf C$. Comparison with Betti cohomology shows that the rational classes $\operatorname{ch}_i(P_s)$ have finite geometric monodromy orbits. After a connected finite \'etale cover of $S_{\mathbf C}$, all these classes are invariant.

By \cite[Corollaire~4.1.2]{DeligneII}, the monodromy-invariant part is a constant subvariation of Hodge structures. Thus the flat extension of $\operatorname{ch}_i(P_s)$ has type $(i,i)$ throughout this cover. Let $A$ be the completed local ring at a point above $s$. On each quotient $A/\mathfrak m_A^{j+1}$, the horizontal lift of $\operatorname{ch}_i(P_s)$ belongs to the $i$-th Hodge filtration. The analytic flat section and the de Rham stratifying map agree, as in \cite[Lemma~5.5]{Rienks}.

Apply \cite[Proposition~8.6]{Rienks} successively to the quotients $A/\mathfrak m_A^{j+1}$. Its hypotheses hold because the families are smooth and projective and the source fibre has trivial canonical bundle. It gives a compatible sequence of perfect kernels, each defining a fully faithful functor, and an equivalence when $P_s$ does. By \cite[Proposition~3.6.1]{LieblichComplexes}, this sequence comes from a perfect complex on $Z_A$. The adjunction unit, and also the counit in the equivalence case, are isomorphisms: their cones vanish on the closed fibre and hence vanish over $A$ by properness and derived Nakayama. Restricting to the fraction field gives the required functor after an extension of $K(S)$.

Existence of such a functor descends along extensions of algebraically closed fields. To see this, spread a perfect kernel, its adjoint and the relevant adjunction isomorphisms over a finitely generated algebra over the smaller field. After shrinking, the cones of the adjunction maps vanish by properness. A closed point then gives the desired kernel over the smaller algebraically closed field. This proves the implication for the geometric generic fibres.

Finally, choose an affine open of $S$ and a finite dominant map to affine space. After shrinking the target, this map is \'etale. Hilbert irreducibility applied to the composite finite cover gives a Zariski dense set of rational points of the target with connected inverse image in $S'$. Their images in $S$ have degree bounded by the degree of the finite map and have connected inverse image in $S'$.
\end{proof}

\begin{theorem}\label{thm:number_field_reduction}
Fix any two deformation types of projective irreducible holomorphic symplectic manifolds. The implication
$$X\sim_{\mathbb L}Y\quad\Longrightarrow\quad D^b(X)\simeq D^b(Y)$$
holds for all complex pairs of these types if it holds for all such pairs defined over number fields, where both comparisons are made after extension to $\mathbf C$.

More precisely, if the implication fails for a complex pair, then there are a number field $K$, a smooth geometrically integral $K$-variety $S$, and smooth projective families $X,Y\to S$ whose geometric generic fibres are not derived equivalent, such that every geometric fibre satisfies one fixed $\mathbb L$-equivalence relation and the non-derived-equivalent fibres contain a Zariski dense set of closed points of bounded degree over $K$.
\end{theorem}

\begin{proof}
Choose a finitely generated field of definition for the pair and for a finite expression proving $\mathbb L^r([X]-[Y])=0$. Such an expression involves finitely many varieties, closed decompositions and isomorphisms. Spread these data over a smooth geometrically integral model $S$ over a number field. After shrinking $S$, all the decompositions and isomorphisms remain valid, the two families are smooth and projective, and every complex fibre has the prescribed deformation type. The same finite expression therefore gives $\mathbb L^r([X_{\bar s}]-[Y_{\bar s}])=0$ at every geometric point of $S$.

The geometric generic fibres are not derived equivalent, since an equivalence would persist after extension to the original complex pair. Lemma~\ref{lem:full_image_specialization} gives a Zariski dense set of closed points of bounded degree whose geometric fibres are not derived equivalent. Every residue field is a number field, proving both assertions.
\end{proof}

\section{Integral correspondences on Hilbert schemes}\label{sec:hilbert-integral}

For a smooth projective surface $S$, write $S^{[n]}$ for its Hilbert scheme of length-$n$ subschemes. The surfaces in this section may be disconnected. Composition of Chow correspondences uses the refined diagonal of the middle factor; composition in $K$-theory uses derived tensor product and proper pushforward.

With rational coefficients, de Cataldo and Migliorini describe the motive of $S^{[n]}$ by symmetric products of $S$ \cite[Theorem~6.2.1]{deCataldoMigliorini}. Totaro proves that a surface with a direct sum of integral Tate motives has the same property in every Hilbert length, and asks whether the integral motive of the surface determines that of its Hilbert schemes \cite[Introduction and Theorem~4.1]{Totaro}. The following correspondence construction establishes this determination for smooth projective complex surfaces.

\begin{theorem}\label{thm:integral-hilbert-operation}
For each $n\geq1$ there are operations
$$
\mathcal P_n^{\mathrm{CH}}\colon\CH^2(S\times T)\longrightarrow
 \CH^{2n}(S^{[n]}\times T^{[n]}),\qquad
\mathcal P_n^K\colon K_0(S\times T)\longrightarrow K_0(S^{[n]}\times T^{[n]}).
$$
They preserve identities and composition and extend to every localization of $\ZZ$. The Chow operation commutes with transpose. Consequently an isomorphism of integral Chow motives of surfaces induces one for their Hilbert schemes in every length. An isometry of their Chow motives induces an isometry in every length.
\end{theorem}

The dependence on the input correspondence is nonlinear. Their construction first uses powers of equivariant kernels and then extracts cycles with prescribed support. Keeping that support is what permits integral coefficients.

\begin{lemma}\label{lem:finite-correspondences}
Put $W=S\times T$. Let $B(W)$ be generated by integral surfaces in $W$ finite over both factors, with relations given by differences of fibre cycles of integral threefolds in $W\times\mathbf P^1$ finite over both $S\times\mathbf P^1$ and $T\times\mathbf P^1$. Then the natural map
$$B(W)\longrightarrow\CH^2(W)$$
is an isomorphism.
\end{lemma}
\begin{proof}
The fibre bound of a cycle is the maximum dimension of a fibre of either projection. For a family, take this maximum over all parameters. The possible positive bounds are one and two.

Choose a very ample line bundle $\mathcal L$ whose full space of sections separates first jets at every set of at most eight distinct points. Vary five sections independently in $H^0(W,\mathcal L)$. A general choice gives a finite flat map $f\colon W\to\mathbf P^4$, and its values and first derivatives at those points vary independently. Fix an invertible matrix $g$ with five distinct eigenvalues and set
$$R=f^*f_*-1,\qquad L=f^*g_*f_*.$$
The residual cycle $RA$ is effective for effective $A$. At a point of its support, either another point of $A$ has the same image, or the point belongs to $A$ and $f$ is ramified there. These operations commute with fibre cycles; on a family all components still dominate the parameter.

For any finite collection of cycles and families of fibre bound $b>0$, a general $f$ makes their residual cycles have bound at most $b-1$. Here is the dimension estimate, including the parameter. Fix a point of one factor and choose four distinct points $v_i$ in its fibre, with distinct $f(v_i)$, in the residual support. The factor point and parameter contribute at most three dimensions. A ramification witness $v_i\in A$ contributes at most $b$ dimensions and one independent first-jet equation. A distinct-point witness $z_i\in A$ with $f(v_i)=f(z_i)$ contributes at most four dimensions and four equations. The witnesses are distinct, so jet separation makes the conditions independent. The incidence has dimension at most
$$3+4(b-1)<4b.$$
A fibre of dimension $b$ would instead give a $4b$-dimensional set of quadruples. This proves the estimate for both projections.

For $L$, the same argument gives fibre bound zero. If a curve occurred in a fibre, choose four general points $v_i$ on it with distinct images and $f(v_i)\ne g f(v_j)$ for all $i,j$. The four witnesses $z_i\in A$ with $f(v_i)=g f(z_i)$ are distinct from the $v_i$. Each pair contributes four dimensions and four equations, leaving at most three dimensions, whereas the curve supplies four.

For a fixed cycle the argument also applies to the pencil of matrices spanned by $1$ and $g$, away from its identity member. Each nonidentity member has only finitely many fixed points. Its finitely many singular members have rank four; choose $f$ so their point centres miss the images of the finitely many cycles under consideration. The pencil is then a morphism on these images, finite on each surface by ampleness. Its pushed fibre cycles, and their flat pullbacks, are consequently the stated cycles at every parameter.

This pencil gives $A\sim LA-RA$, reducing the positive fibre bound and proving surjectivity. For injectivity, express a finite cycle $A$ rationally equivalent to zero as a finite sum of fibre differences of families of bound $b$. Apply $R$ to obtain such an expression for $RA$ with bound $b-1$, and apply $L$ to obtain one for $LA$ with bound zero. The pencil relates $A+RA$ to $LA$ through a family of bound zero: at the identity member use the residual estimate with the finite cycle $A$ regarded as having bound at most one. Thus $A$ has a presentation with bound $b-1$. Repetition proves injectivity.
\end{proof}

\begin{lemma}\label{lem:kernel-power}
There are operations $\mathcal P_n^K$ as in Theorem~\ref{thm:integral-hilbert-operation}, preserving identities and composition. They are compatible with supports. If $P$ has support $A\subset S\times T$, then $\mathcal P_n^K(P)$ is supported on the locus $A^{[n]}$ of pairs of subschemes whose cycles admit orderings matched termwise by $A$.
\end{lemma}
\begin{proof}
Let $G=\mathfrak S_n$. For a perfect kernel $P$ on $S\times T$, its external power $P^{\boxtimes n}$ has the simultaneous $G$-action with the symmetry signs of complexes. Induce this action from the diagonal subgroup to $G\times G$. This gives a kernel between $[S^n/G]$ and $[T^n/G]$.

The class depends only on $[P]$, including in the Grothendieck group with support. Indeed, the series of external powers is multiplicative on triangles for the product given by external product followed by induction from $\mathfrak S_i\times\mathfrak S_j$. For a short exact sequence, filter the tensor power by the number of quotient factors. For a triangle, use its cone and the acyclic cone of the identity; the shift gives the inverse series. Series with constant coefficient one have integral inverses. D\'evissage identifies the supported Grothendieck group with $G_0(A)$.

The induced kernels preserve convolution, as in \cite[Lemma~5 and Proposition~8]{Ploog}. Before induction this is the equivariant relative K\"unneth formula. After induction, label the two summands by $(g,h)\in G^2$. The middle group acts freely on the pairs with fixed product $hg$. Taking invariants identifies their sum with the summand labelled $(1,hg)$. The outer diagonal acts there by the simultaneous action on the convolution. The diagonal kernel becomes the sum of the graphs of group elements, which is the identity kernel of the quotient stack.

Transport by the Bridgeland--King--Reid--Haiman equivalence
$$D^b(S^{[n]})\simeq D^b_G(S^n)$$
and its inverse; see \cite[Theorems~2.6--2.7 and Corollary~2.8]{Krug}. The equivalence kernel is the structure sheaf of the isospectral Hilbert scheme, and its inverse is the right adjoint kernel. Both are supported on incidence of a subscheme with an ordering of its cycle. Hence the transported kernel has support in $A^{[n]}$. The convolution identities are identities of kernels and therefore remain valid in any supported Grothendieck group containing their supports. For disconnected surfaces, apply the construction on each distribution of lengths, inducing from the corresponding product of symmetric groups.
\end{proof}

\begin{lemma}\label{lem:supported-leading-cycles}
Let $D$ be a scheme of finite type over $\CC$, and filter $G_0(D)$ by dimension of support. Proper pushforward and refined Tor pullback along a regular embedding are compatible with their Chow counterparts through the maps $\CH_k(D)\to\operatorname{gr}_kG_0(D)$. In top dimension these maps are isomorphisms, by generic lengths. Consequently, if the image support of a convolution has at most its expected dimension, its top cycle is the composition of the top cycles of the kernels, including in the presence of excess intersection.
\end{lemma}
\begin{proof}
The map $[V]\mapsto[\mathcal O_V]$ gives a surjection
$$\CH_k(D)\longrightarrow\operatorname{gr}_kG_0(D).$$
The divisor sequence on a normalization proves compatibility with rational equivalence, and generic lengths prove compatibility with proper pushforward. In top dimension generic lengths give its inverse.

For a vector bundle $p\colon N\to D$ of rank $d$, flat pullback identifies the support filtrations with a shift by $d$. This follows inductively from the preceding surjection and Chow homotopy invariance \cite[Theorem~3.3]{Fulton}; in particular the filtration below dimension $d$ vanishes on $N$. The alternating-Tor pullback by the zero section is a left inverse, hence the inverse, and induces inverse Chow homotopy invariance on leading cycles.

For a regular embedding $Y\hookrightarrow P$ of codimension $d$ and a map $D\to P$, reduce to an integral $V\subset D$ and put $V'=V\times_PY$. Deform to the normal cone as in \cite[\S6.2]{Fulton}. In an affine chart with ideal $I$ of $V'$ in $V$, the deformation ring is $B[t,I/t]$; quotient by the elements $I/t$ gives $(B/I)[t]$. Thus the refined Tor pullback lies on the constant family $V'\times\mathbf A^1$. Its restrictions at zero and one agree by homotopy invariance. Flatness and the local Koszul complexes identify these restrictions with the Tor pullbacks on the fibres. At zero this is the inverse vector-bundle pullback of the normal cone, whose leading cycle is the normal-cone cycle defining refined Gysin pullback. This proves the assertion and the filtration shift by $d$. Apply it to the diagonal of the middle factor and then push forward to obtain the convolution formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integral-hilbert-operation}]
Let $A\subset S\times T$ be finite over both factors. Its induced Hilbert support $A^{[n]}$ is closed by properness. On a stratum where the two cycles have respectively $l$ and $m$ distinct support points, the cycles vary in dimension at most $2\min(l,m)$: either cycle leaves only finitely many possibilities for the other. The punctual Hilbert scheme of length $j$ has dimension $j-1$ \cite{Briancon}. Therefore
$$\dim A^{[n]}\leq2\min(l,m)+(n-l)+(n-m)\leq2n.$$
If at least one matched pair must lie in a fixed subset of $A$ of dimension at most one, the bound decreases strictly. To see this, project to either surface: the marked support point moves in dimension at most one instead of two, and the finite correspondence leaves only finitely many choices on the other surface.

Represent a signed finite surface cycle on $A$ by a perfect class $P$ supported on $A$ and take the top cycle of $\mathcal P_n^K(P)$ on $A^{[n]}$. This depends only on the original surface cycle. Indeed two such classes differ by classes supported in dimension at most one. The power-series expansion in Lemma~\ref{lem:kernel-power} expresses the difference of their powers as terms each having at least one factor of that lower support dimension. Their transported supports have dimension less than $2n$, so their top cycles vanish. Enlarging the finite support does not change the result; shifts represent negative coefficients.

For a finite family in Lemma~\ref{lem:finite-correspondences}, use its structure sheaf and perform the construction relative to $\mathbf P^1$. Derived restriction to a parameter commutes with the external products, the smooth-projection convolutions and invariants. The resulting support has dimension at most $2n+1$, with fibres of dimension at most $2n$. Lemma~\ref{lem:supported-leading-cycles} identifies the refined pullback of its top cycle with the operation on each fibre cycle. These restrictions are rationally equivalent in the ambient product. One may add any fixed signed finite cycle throughout the family; hence the relation can be substituted inside an arbitrary signed sum, despite nonadditivity. Lemma~\ref{lem:finite-correspondences} now gives the Chow operation.

For finite supports $A\subset S\times T$ and $B\subset T\times U$, the image $C$ of $A\times_TB$ is again finite over both outer factors. Both convolutions of powered kernels are supported on $C^{[n]}$, of dimension at most $2n$. The kernel composition identity and Lemma~\ref{lem:supported-leading-cycles} identify their top cycles. This is the required composition law. The diagonal kernel gives the diagonal cycle.

The operations extend over a localization $R$ of $\ZZ$ by finite binomial expansions. For an integral input $P$, its value on $kP$, for $k\geq0$, is an integral linear combination of $\binom{k}{j}$, $0\leq j\leq n$. Group the external-power terms according to the subset of the $k$ copies they use. Their coefficients are recovered by finite differences and are independent of all choices. For $P/d$ with $d$ invertible in $R$, evaluate at $k=1/d$. These binomial values belong to $R$, since they are integral at each prime not inverted. Finite differences also prove that identities on nonnegative integers persist after this substitution. Applying this to integer multiples and to two variables proves independence of clearing denominators, including torsion killed by localization, and preserves the composition law.

Finally, for a perfect kernel between smooth varieties of the same dimension $d$, the right adjoint is its dual, tensored with the source canonical bundle, shifted by $d$, and transposed. On a support of dimension $d$ its top cycle is the transpose of the original: generic duality contributes $(-1)^d$ and the shift contributes the same sign. External powers, diagonal induction and transport by equivalences commute with right adjoints; the surface dimension is even, so permutations introduce no further canonical-bundle sign. Thus
$$\mathcal P_n^K(P^R)\simeq\mathcal P_n^K(P)^R.$$
Taking top cycles first in dimension two and then in dimension $2n$ proves transpose compatibility. Inverse correspondences, or transpose inverses, therefore remain inverses after applying the operation.
\end{proof}

\begin{corollary}\label{cor:hilbert-stable-motives}
If surface motives become isomorphic after adjoining a common surface motive, then the motives of their equal-length Hilbert schemes have equal classes in the split Grothendieck group, in every length. The same assertion holds for stable isometry classes of Chow motives with forms.
\end{corollary}
\begin{proof}
The Hilbert scheme of a disjoint union decomposes by distributions of lengths. Thus the generating series of motive classes takes direct sums of surface motives to products. The series of the common summand has constant term one and can be cancelled. For forms, transpose compatibility gives the same product identity for orthogonal sums, and equality in the group completion means stable isometry.
\end{proof}

\section{Examples and geometric consequences}\label{sec:examples}\label{sec:integral-motives}

Let $J$ be the smooth projective elliptic K3 surface with Weierstrass equation
$$
    y^2=x^3+u^3x+u^8.
$$
Put $M=T_J$. By \cite[Theorem~2 and Tables~3--4]{LSY}, the lattice $M$ has rank six and absolute discriminant seven. The surface has an automorphism of order seven whose action $\zeta$ on $M$ identifies
$$
    E=\operatorname{End}_{\mathrm{HS}}(M_{\mathbf Q})=\mathbf Q(\zeta),
    \qquad O=\mathbf Z[\zeta].
$$
Thus $M$ is an invertible $O$-module, and the adjoint involution on $E$ is complex conjugation. Set
$$
    \theta=\zeta+\zeta^{-1},\qquad g=\theta^7.
$$
The sign of the last term in the model of \cite{LSY} is changed by $(x,y)\mapsto(-x,iy)$.

For $t\in M$ whose image in $M/2M$ is nonzero, let $X_t\to\mathbf P^1$ be the genus-one torsor of $J$ corresponding to
$$
    \alpha_t\colon M\longrightarrow\mathbf Q/\mathbf Z,
    \qquad x\longmapsto\frac{(x,t)}4\bmod\mathbf Z.
$$
Its period and multisection index are four, and
$$
    T_{X_t}\simeq K_t:=\{x\in M:(x,t)\in4\mathbf Z\}
$$
by \cite[Lemma~4.4 and Theorem~4.13]{MS}. In particular, $\rho(X_t)=16$.

\begin{theorem}\label{thm:integral-motive-example}
For every such $t$, the projective K3 surfaces $X_t$ and $X_{gt}$ satisfy
$$
    \mathfrak h(X_t)_{\mathbf Z}\simeq\mathfrak h(X_{gt})_{\mathbf Z},
    \qquad
    D^b(X_t)\not\simeq D^b(X_{gt}).
$$
Their integral Chow motives are not isomorphic as algebra objects. Their rational Chow motives are isomorphic as Frobenius algebra objects.
\end{theorem}

\subsection{The integral Hodge structures}

Write $\eta_3=\zeta^3+\zeta^{-3}$. The minimal polynomial of $\theta$ is $z^3+z^2-2z-1$, so $\theta$ is a unit. Reduction in $\mathbf Z[\zeta]$ gives
$$
    g\equiv-1-2\eta_3\pmod{4O},\qquad
    g^2\equiv1\pmod{4O}.
$$
The elements $\eta_3$ and $1+\eta_3$ are units at two. Indeed, their residues belong to the real residue field $\mathbf F_8$, and the reduction $z^3+z^2+1$ of the minimal polynomial has neither zero nor one as a root.

\begin{lemma}\label{lem:kernel-comparison}
Multiplication by $g$ gives isomorphisms
$$
    gK_t=K_{gt},\qquad gK_t^\vee=K_{gt}^\vee.
$$
The lattices $K_t$ and $K_{gt}$ are not Hodge isometric.
\end{lemma}
\begin{proof}
The first equality follows from self-adjointness of $g$, its invertibility on $M$, and $g^2\equiv1$ modulo four. Since
$$
    K_t^\vee=M^\vee+\mathbf Z\,t/4,
$$
the same argument gives the second equality.

For any primitive normal $s$ modulo four, $OK_s=M$. It is enough to check this at two. The image of $K_s$ in $M/2M$ is a hyperplane of dimension five. Since
$$
    O/2O\simeq\mathbf F_8\times\mathbf F_8,
$$
every proper $O/2O$-submodule of $M/2M$ has dimension at most three. Hence the hyperplane generates $M/2M$ over $O/2O$, and Nakayama's lemma applies.

A Hodge isometry between the two kernels is multiplication by some $a\in E$ with $a\bar a=1$. Taking $O$-spans shows that $aM=M$, so $a$ is a unit of $O$. All its complex conjugates have absolute value one, and therefore $a\in\{\pm\zeta^j\}$.

Both kernels reduce to the same hyperplane modulo two. If $\zeta^j$ preserves that hyperplane, its action on the one-dimensional quotient over $\mathbf F_2$ is the identity. For $7\nmid j$, however, $\zeta^j-1$ is invertible on $M/2M$. Thus $7\mid j$, and an isometry would force the two kernels to coincide. This would give $gt\equiv\pm t$ modulo $4M$. The displayed congruence for $g$ excludes both possibilities because $t$ is primitive at two and $\eta_3,1+\eta_3$ are dyadic units.
\end{proof}

\begin{proposition}\label{prop:example-conductor}
Let $R=\operatorname{End}_{\mathrm{HS}}(K_t)$ and $\mathfrak f=(R:O)$. Then
$$
    4O\subseteq\mathfrak f\subseteq R\subsetneq O,
    \qquad R_p=O_p\quad(p\ne2).
$$
The image of $g$ in the group $G_R$ of \eqref{eq:conductor-group} has order two.
\end{proposition}
\begin{proof}
The inclusions $4O\,K_t\subseteq4M\subseteq K_t$ give $4O\subseteq R$, hence $4O\subseteq\mathfrak f$. If $R=O$, then $K_t=OK_t=M$, contrary to $[M:K_t]=4$. The assertion at odd primes follows.

Since $g$ is real and $g^2\equiv1$ modulo $4O$, its adjoint norm belongs to $R_2^\times$. Thus $g\in D_2$, and its class in $G_R$ has order dividing two. If this class vanished, there would be $a\in U(O)$ with $g/a\in R_2^\times$. At all odd primes $R_p=O_p$, so $g/a\in R^\times$ globally. It would follow that $gK_t=aK_t$, and multiplication by $a$ would give the Hodge isometry excluded by Lemma~\ref{lem:kernel-comparison}.
\end{proof}

\begin{lemma}\label{lem:hodge-gluing-unpaired}
The map $g\colon K_t\to K_{gt}$ extends to an isomorphism of integral Hodge structures
$$
    H^2(X_t,\mathbf Z)\simeq H^2(X_{gt},\mathbf Z).
$$
\end{lemma}
\begin{proof}
Put $N_i=\operatorname{NS}(X_i)$, where $X_1=X_t$ and $X_2=X_{gt}$. The unimodular gluings of $N_i$ and $K_i$ identify $N_i^\vee/N_i$ with $K_i^\vee/K_i$. Lemma~\ref{lem:kernel-comparison} therefore prescribes an isomorphism of the finite groups $N_1^\vee/N_1$ and $N_2^\vee/N_2$.

Each group needs at most two generators. At two this follows from the successive cyclic quotients in $K_i\subset M\subset K_i^\vee$, since $M$ is unimodular there; at seven the group is cyclic. Since $\operatorname{rank}N_i=16$, the prescribed group isomorphism lifts to an isomorphism of pairs
$$
    (N_1^\vee,N_1)\simeq(N_2^\vee,N_2).
$$
To see this, choose Smith bases. At each prime dividing the exponent, lift the map on the coordinates with nontrivial quotient and use a coordinate with trivial quotient to correct the determinant to one. Combine the resulting matrices by the Chinese remainder theorem and lift the matrix in the corresponding special linear group to an integral matrix. This gives an isomorphism inducing the prescribed map on the quotients. Gluing it with $g$ yields the required Hodge isomorphism.
\end{proof}

\subsection{Integral correspondences}

For twisted sheaves we use the algebraic Chern character of \cite[\S2.1]{HuyMot}, with compatible finite-order cocycles for the Brauer classes. Its functoriality identifies convolution of kernels with composition of their cohomological correspondences.

\begin{lemma}\label{lem:integral-mukai}
Let $V,W$ be projective K3 surfaces and let $F$ be a perfect complex on $V\times W$. The component of its Mukai vector acting from $T_V$ to $T_W$ is induced by an integral codimension-two cycle.
\end{lemma}
\begin{proof}
Write
$$
    c_1(F)=p_V^*D_V+p_W^*D_W.
$$
After projection to the middle cohomology of both factors, the class $\operatorname{ch}_2(F)$ is represented by $D_V\times D_W-c_2(F)$. The remaining terms of the Mukai vector are pulled back from one factor or are products of divisor classes.
\end{proof}

\begin{lemma}\label{lem:graph-transport}
For every $c\in O$, there is an integral cycle on $X_t\times X_{gt}$ whose transcendental action, in the common rational space $M_{\mathbf Q}$, is $4c$.
\end{lemma}
\begin{proof}
The identifications $T_{X_s}=\ker\alpha_s$ give Fourier--Mukai equivalences
$$
    D^b(X_s)\simeq D^b(J,\alpha_s)
$$
whose rational transcendental maps are the prescribed inclusions. Here $\rho=16$, so one may use \cite[Proposition~7.7 and Corollary~7.8]{HS}; the prescribed transcendental isometry extends to the twisted Mukai lattices, and its orientation can be corrected on the algebraic complement.

It is enough to realize $4\zeta^j$. On the graph $\Gamma_j$ of the corresponding automorphism of $J$, the restriction of the cross Brauer class has order dividing four. The period--index theorem \cite{dJ}, followed by coherent extension and the double dual on the smooth surface, provides a twisted locally free sheaf of rank four. Its pushforward $F_j$ to $J\times J$ satisfies
$$
    \operatorname{ch}_0(F_j)=\operatorname{ch}_1(F_j)=0,
    \qquad \operatorname{ch}_2(F_j)=4[\Gamma_j].
$$
These identities are unchanged by the exponential factors in a choice of twisted Chern character. The higher components give zero on the rational transcendental spaces. Convolve $F_j$ with the two equivalence kernels. The outer twists cancel, giving an ordinary perfect complex on $X_t\times X_{gt}$. Multiplicativity and functoriality of the twisted Chern character \cite[\S2.1]{HuyMot} therefore give the transcendental action $4\zeta^j$. Apply Lemma~\ref{lem:integral-mukai} to obtain the integral codimension-two cycle. The powers of $\zeta$ generate $O$ additively.
\end{proof}

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:auxiliary-prime}
Put
$$
    b=1+\zeta^2-\zeta^{-2},\qquad \psi=b/\bar b,\qquad \ell=29.
$$
Then
$$
    \psi\bar\psi=1,\qquad
    \psi\equiv g\pmod{4O_2},\qquad
    \psi K_t\otimes\mathbf Z[1/\ell]=K_{gt}\otimes\mathbf Z[1/\ell].
$$
Moreover, $\ell^2\psi\in O$, and an integral correspondence on $X_t\times X_{gt}$ acts on the transcendental spaces by $\ell^2\psi$.
\end{lemma}
\begin{proof}
The identities
$$
    b\bar b=3-\eta_3,\qquad b+\bar b=2
$$
give $N_{E/\mathbf Q}(b)=29$, because the minimal polynomial of $\eta_3$ takes the value $29$ at $3$. Thus $(b)$ and $(\bar b)$ are distinct primes above $29$. Reduction modulo $4O$ gives $b\equiv g\bar b$. Consequently $\psi\bar\psi=1$, $\psi\equiv g$ modulo four at two, and the only nonzero valuations of $\psi$ are $1$ and $-1$ at these two primes. This proves $\ell^2\psi\in O$ and the lattice comparison. At two, use the congruence with $g$; at every other prime apart from $\ell$, both kernels are $M$.

The intersections
$$
    K_t\cap\psi^{-1}K_{gt},\qquad \psi K_t\cap K_{gt}
$$
have cyclic index $\ell$ in their respective kernels. They are therefore kernels of Brauer characters $\beta_1,\beta_2$ of order $\ell$ on $X_t,X_{gt}$. Their isometry induced by $\psi$ gives a twisted Fourier--Mukai equivalence by \cite[Proposition~7.7 and Corollary~7.8]{HS}. Tensor its kernel by twisted locally free sheaves of rank $\ell$ on the two factors, with the opposite twists. Such sheaves exist by \cite{dJ}. In the chosen Chern character, the positive-degree terms of these sheaves are algebraic. Their degree-two terms pair trivially with the transcendental lattice, and their degree-four terms give zero by dimension. Thus tensoring at each end multiplies the transcendental action by $\ell$. The resulting ordinary perfect complex has transcendental action $\ell^2\psi$, and Lemma~\ref{lem:integral-mukai} gives an integral cycle with this action.
\end{proof}

\begin{proposition}\label{prop:integral-realization-g}
The isomorphism of integral Hodge structures in Lemma~\ref{lem:hodge-gluing-unpaired}, and its inverse, are induced by integral algebraic correspondences.
\end{proposition}
\begin{proof}
Since $\ell$ is odd,
$$
    \ell^2\psi\equiv g\pmod{4O}.
$$
Subtract from the correspondence of Lemma~\ref{lem:auxiliary-prime} a correspondence supplied by Lemma~\ref{lem:graph-transport}. This realizes $g$ integrally on the transcendental lattice. Apply the same construction with the surfaces reversed and the residue $g^{-1}$ to realize $g^{-1}$.

Let $\gamma$ be the Hodge isomorphism of Lemma~\ref{lem:hodge-gluing-unpaired}, and let $Z$ be the cycle realizing its restriction to the transcendental lattice. The difference $\gamma-Z_*$ vanishes on $K_t$ and has algebraic image. By unimodularity it factors through
$$
    H^2(X_t,\mathbf Z)/K_t\simeq N_1^\vee
$$
with values in $N_2$. Every such map is induced by a sum of products of divisors. Adding these products to $Z$ realizes $\gamma$. The same correction realizes $\gamma^{-1}$.
\end{proof}

\subsection{The Chow motives}

\begin{lemma}\label{lem:torsion-free-correspondences}
For any projective complex K3 surfaces $V,W$, the group $\operatorname{CH}^2(V\times W)$ is torsion-free.
\end{lemma}
\begin{proof}
The torsion cycle map in codimension two is injective \cite[Corollaire~4]{CTSS}. For every prime $\ell$, its target
$$
    H^3(V\times W,\mathbf Q_\ell/\mathbf Z_\ell(2))
$$
vanishes: integral cohomology of $V\times W$ is torsion-free and concentrated in even degrees. Thus there is no $\ell$-primary torsion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integral-motive-example}]
The integral Hodge isomorphisms of Proposition~\ref{prop:integral-realization-g} can be made the identity in degrees zero and four by adding integral multiples of the two point--surface correspondences. This gives morphisms
$$
    f\colon\mathfrak h(X_t)_{\mathbf Z}\longrightarrow\mathfrak h(X_{gt})_{\mathbf Z},
    \qquad
    f'\colon\mathfrak h(X_{gt})_{\mathbf Z}\longrightarrow\mathfrak h(X_t)_{\mathbf Z}.
$$
Their composites act as the identity on cohomology.

The surface $J$ is dominated by the Fermat surface of degree fourteen \cite[Theorem~5]{LSY}, which is dominated by a product of curves \cite[Theorem~I]{ShiodaKatsura}. Hence its rational Chow motive is finite-dimensional in the sense of Kimura. By \cite[Theorem~2.1]{HuyMot}, each torsor has the same rational Chow motive as $J$, so the same finiteness holds for $X_t$ and $X_{gt}$. Kimura's nilpotence theorem \cite[Proposition~7.5]{Kimura} implies that $f'f-1$ and $ff'-1$ are nilpotent after tensoring with $\mathbf Q$. Lemma~\ref{lem:torsion-free-correspondences} makes the same identities hold integrally. Finite geometric series give a left and a right inverse of $f$, so $f$ is an isomorphism of integral Chow motives.

Lemma~\ref{lem:kernel-comparison} and derived Torelli show that the two surfaces are not derived equivalent. An isomorphism of their integral Chow motives as algebra objects would make the surfaces isomorphic by \cite[Theorem~3.3]{FuVial}, which is impossible.

Finally, the two rational transcendental Hodge lattices are both $M_{\mathbf Q}$ with its original form. Thus the surfaces are isogenous. Their rational Chow motives are isomorphic as Frobenius algebra objects by \cite[Corollary~2]{FuVial}.
\end{proof}

\begin{corollary}\label{cor:integral-hilbert-examples}
For the K3 pair of Theorem~\ref{thm:integral-motive-example}, and for every $n\geq1$,
$$\mathfrak h(X_t^{[n]})_{\ZZ}\simeq\mathfrak h(X_{gt}^{[n]})_{\ZZ},
\qquad D^b(X_t^{[n]})\not\simeq D^b(X_{gt}^{[n]}).$$
Their rational Chow motives are isomorphic as Frobenius algebra objects.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:integral-hilbert-operation} to the integral motive isomorphism. Non-derived-equivalence follows from \cite[Corollary~9.7]{Beckmann}. The rational Frobenius statement is \cite[Corollary~1]{FuVial}.
\end{proof}

\subsection{A criterion for integral correspondence realization}

Let $J$ be a projective K3 surface, put $M=T_J$, and suppose
$$E=\End_{\HS}(M_{\QQ}),\qquad O=\End_{\HS}(M)$$
are a CM field and its full ring of integers. Assume that $M$ has rank one over $O$ and that the actions of automorphisms of $J$ generate $O$ additively. Write $d=\rk M$, $F=E^+$, and let $l(A)$ denote the minimum number of generators of a finite abelian group $A$. Impose
\begin{equation}\label{eq:seed-embedding-bound}
22-d\geq\max\{l(M^\vee/M),2\}+2.
\end{equation}
Fix $m\geq2$ coprime to $\disc M$, and suppose $E/F$ is unramified at primes dividing $m$. Let $X_i$ be twisted Fourier--Mukai partners of $(J,\alpha_i)$ with $\alpha_i$ of order $m$, and use the isometric identifications
$$K_i=T(X_i)=\ker(\alpha_i\colon M\to\QQ/\ZZ),\qquad OK_i=M.$$
The bound \eqref{eq:seed-embedding-bound} permits equivalences with these prescribed transcendental maps. The discriminant length of $K_i$, and of its cyclic-index modification at a new prime, is at most $\max\{l(M^\vee/M),2\}$; apply \cite[Corollary~7.8 and Remark~7.11]{HS}.

\begin{proposition}\label{prop:integral-realization-criterion}
Let $\gamma\colon H^2(X_1,\ZZ)\to H^2(X_2,\ZZ)$ be a Hodge isomorphism, with transcendental action $c\in E^\times$. If
\begin{equation}\label{eq:scalar-square-norm}
c\bar c\equiv s^2\pmod{mO}\qquad\text{for some }s\in(\ZZ/m)^\times,
\end{equation}
then $\gamma$ and its inverse are induced by integral correspondences. If $\mathfrak h(J)_{\QQ}$ is finite-dimensional, then $\mathfrak h(X_1)_{\ZZ}\simeq\mathfrak h(X_2)_{\ZZ}$.
\end{proposition}
\begin{proof}
Taking $O$-spans gives $cM=M$, hence $c\in O^\times$. The graph-transport argument of Lemma~\ref{lem:graph-transport}, with $m$ in place of four, shows that integral cycle actions on $X_1\times X_2$ contain $mO$: the restricted cross Brauer classes on the automorphism graphs admit rank-$m$ twisted bundles.

Set $u=s^{-1}c$ modulo $mO$. Then $u\bar u=1$. Hilbert 90 for the finite unramified quadratic algebras gives $b_0\in(O/mO)^\times$ with $u=b_0/\bar b_0$. This follows first over residue fields and then by the residue trace on successive principal-unit quotients; split factors are immediate. The prime-ideal theorem in ray classes \cite{Neukirch} gives a degree-one prime in the ray class of a lift of $b_0$ modulo $mO$, outside any prescribed finite set. It is principal, say $(b)$, with $b\equiv b_0\pmod{mO}$ and norm a rational prime $\ell\nmid m\disc(E)$. Its conjugate is distinct. Put $\psi=b/\bar b$. Then $\psi\bar\psi=1$, its residue modulo $m$ in $O[1/\ell]$ is $u$, and $\psi K_1=K_2$ away from $\ell$. At $\ell$ the intersection lattices have cyclic index $\ell$, since the only nonzero valuations of $\psi$ are $1$ and $-1$ at these degree-one primes.

Twisted derived Torelli and rank-$\ell$ untwisting on both factors, as in Lemma~\ref{lem:auxiliary-prime}, realize $\ell^2\psi$ by an integral cycle. Choose $k\geq2$ with $\ell^k\equiv1\pmod m$ and an integer $a\equiv s\pmod m$. The algebraic scalar $a\ell^k\psi$ belongs to $O$ and is congruent to $c$ modulo $mO$. Subtraction realizes $c$ integrally. Products of divisors correct the algebraic part to give exactly $\gamma$. Apply the same argument to $\gamma^{-1}$. The final motive assertion follows from the rational motive comparison with $J$, Kimura nilpotence and torsion-freeness of codimension-two Chow groups of K3 products, as in Theorem~\ref{thm:integral-motive-example}.
\end{proof}

\begin{corollary}\label{cor:odd-real-degree-motives}
Suppose $[F:\QQ]$ is odd. Write $\alpha_i=(-,t_i)/m$ and assume
$$\operatorname{Ann}_{O_F}(t_i)=mO_F.$$
Every integral Hodge isomorphism $H^2(X_1,\ZZ)\simeq H^2(X_2,\ZZ)$ is induced by an integral correspondence. If $\mathfrak h(J)_{\QQ}$ is finite-dimensional, the partitions by integral degree-two Hodge structure and by integral Chow motive coincide.
\end{corollary}
\begin{proof}
The transcendental action is a unit $c$ carrying $K_1$ and $K_1^\vee$ to their counterparts. As $K_i^\vee=M^\vee+\ZZ t_i/m$, scalar units $\lambda,\mu$ modulo $m$ satisfy
$$ct_1=\lambda t_2,\qquad\bar c^{-1}t_1=\mu t_2.$$
Thus $c\bar c\equiv v=\lambda/\mu\pmod{mO_F}$. With $f=[F:\QQ]$, norms give $v^f=1$ modulo $m$, since $N_{E/\QQ}(c)=1$. Hence $v=(v^{(f+1)/2})^2$ modulo $m$. Apply Proposition~\ref{prop:integral-realization-criterion}; the converse follows by realization.
\end{proof}

\subsection{Cyclotomic families in six Picard ranks}

For $r\in\{5,7,11,13,17,19\}$, let $J_r$ be the K3 surface with non-symplectic automorphism $\phi$ of order $r$ acting trivially on its N\'eron--Severi group and with $\rk T_{J_r}=r-1$. These elliptic surfaces and their equations are given in \cite[Theorem~2 and Table~4]{LSY}. Put
$$M_r=T_{J_r},\quad E_r=\QQ(\zeta_r),\quad O_r=\ZZ[\zeta_r],
\quad F_r=E_r^+,\quad\theta=\zeta_r+\zeta_r^{-1}.$$
Their discriminants have absolute value $r$, their Picard numbers are $23-r$, and their rational motives are finite-dimensional by Fermat domination. In particular \eqref{eq:seed-embedding-bound} holds in all six cases.

\begin{theorem}\label{thm:cyclotomic-motive-families}
For each $r\in\{5,7,11,13,17,19\}$ there are infinitely many primes $p\geq5$, $p\ne r$, and period-$p$ genus-one torsors $X_p,Y_p$ of $J_r$ with
$$\mathfrak h(X_p)_{\ZZ}\simeq\mathfrak h(Y_p)_{\ZZ},
\qquad D^b(X_p)\not\simeq D^b(Y_p).$$
Their Picard numbers are respectively $18,16,12,10,6,4$. Pairs obtained from distinct $p$ have different transcendental discriminants. For every $n\geq1$, their Hilbert schemes have isomorphic integral Chow motives and inequivalent derived categories. Their rational Chow motives are isomorphic as Frobenius algebra objects in every length.
\end{theorem}
\begin{proof}
Call $p$ admissible if it splits completely in $F_r$ and the real unit
$$g=\theta^{(p-1)/2}$$
has residues $+1$ and $-1$ at two primes above $p$. There are infinitely many such primes. Choose a positive real conjugate $\theta$ and a negative one $\theta'$. None of $\theta,\theta',\theta\theta'$ is a square in $F_r$, since each fails positivity at a real place. Thus $F_r(\sqrt\theta,\sqrt{\theta'})/F_r$ is biquadratic. Chebotarev gives infinitely many degree-one primes whose Frobenius fixes $\sqrt\theta$ and negates $\sqrt{\theta'}$. Their rational primes split completely in $F_r$, and Euler's criterion gives the required signs.

Choose $t\in M_r$ nonzero precisely in two residue components corresponding to opposite signs, and let $K_t,K_{gt}$ be the kernels of $(-,t)/p$ and $(-,gt)/p$. Their torsors exist by \cite[Lemma~4.4 and Theorem~4.13]{MS}. We have
$$gK_t=K_{gt},\qquad gK_t^\vee=K_{gt}^\vee,$$
because $g$ is self-adjoint and $g^2\equiv1\pmod{pO_r}$. Both kernels generate $M_r$ over $O_r$: otherwise an index-$p$ kernel would itself be $O_r$-stable, forcing its perpendicular line to be $\zeta_r$-stable. The two chosen components have distinct $\theta$-eigenvalues, excluding this.

The induced discriminant-group isomorphism lifts to the underlying N\'eron--Severi inclusions by the Smith-basis argument of Lemma~\ref{lem:hodge-gluing-unpaired}; their ranks are at least four and their discriminant lengths at most two. It therefore extends to an integral Hodge isomorphism. Proposition~\ref{prop:integral-realization-criterion} applies with $s=1$, proving the integral motive assertion.

A Hodge isometry of the kernels would be a norm-one unit of $O_r$, hence $\pm\zeta_r^j$. Equality of the normal lines would give
$$\zeta_r^j t=a gt\pmod{pM_r}\qquad(a\in\mathbf F_p^\times).$$
On the two active components, $\zeta_r^j$ would have eigenvalues $a$ and $-a$. Raising to the odd power $r$ gives $a^r=(-a)^r=1$, a contradiction. Derived Torelli proves non-equivalence. The discriminants are $rp^2$, distinguishing the periods. The Hilbert assertions follow from Theorem~\ref{thm:integral-hilbert-operation} and \cite[Corollary~9.7]{Beckmann}. Both rational transcendental lattices are $M_{r,\QQ}$ with its original form, so the surfaces are isogenous. The rational Frobenius assertion follows from \cite[Corollaries~1--2]{FuVial}.
\end{proof}

\subsection{Dyadic quartets and mixed periods}

Return to the order-seven surface $J$, with $M=T_J$ and $O=\ZZ[\zeta]$. Write
$$O\otimes\ZZ_2=A\times A,$$
where $A/\ZZ_2$ is unramified cubic and conjugation exchanges the factors. A primitive normal modulo $2^a$ can be written $t=(u,v)$, with at least one coordinate a unit. Choose the unit coordinate first, retaining the original order when both are units.

\begin{theorem}\label{thm:dyadic-quartets}
Fix $a\geq2$ and a surjective character $M\to\ZZ/2^{a-1}$. Its lifts to $\ZZ/2^a$ give thirty-two pairwise non-derived-equivalent K3 surfaces. They partition into eight quartets by integral Chow motive. For normals $t=(u,v)$ and $t'=(u',v')$ representing the fixed lower character, the criterion is
$$\mathfrak h(X_t)_{\ZZ}\simeq\mathfrak h(X_{t'})_{\ZZ}
\quad\Longleftrightarrow\quad u'v'=uv\pmod{2^aA}.$$
The same partition is obtained from unpaired integral $H^2$. In every Hilbert length, members of a quartet have isomorphic integral Chow motives and inequivalent derived categories.
\end{theorem}
\begin{proof}
There are $2^6$ lifts, and exactly two have each kernel: the units preserving the fixed lower character are $1$ and $1+2^{a-1}$. Every kernel generates $M$ over $O$ by the mod-two hyperplane argument. A Hodge isometry is a root of unity $\pm\zeta^j$; preservation of the common mod-two hyperplane forces $j=0$. Distinct kernels are therefore not derived equivalent.

Suppose a Hodge isomorphism exists, with transcendental scalar $c\in O^\times$. Comparing kernels and duals gives
$$ct=\lambda t',\qquad\bar c^{-1}t=\mu t'\pmod{2^aM},$$
for odd scalar units $\lambda,\mu$. The quotient $c/\bar c$ is a root of unity by Kronecker, and reduces to one at the prime above seven; it is thus a seventh root. After a rotation by a power of $\zeta$, $c$ is real. Its square is scalar modulo $2^aA$, because one normal component is a unit.

For a unit $r\in A$ with $r^2$ scalar modulo $2^a$, a scalar multiple of $r$ has square one modulo $2^a$. Indeed the cubic norm produces a scalar square root: if $r^2=s$, then $(N(r)/s)^2=s$ modulo $2^a$. A root of one in $A/2^aA$ is scalar modulo $2^{a-1}$: for $a\geq3$, apply valuations to $(r-1)(r+1)$, whose factors differ by two; for $a=2$ reduce modulo two. Thus the real unit is scalar modulo $2^{a-1}$. No nontrivial rotation preserves the fixed mod-two hyperplane, so the earlier rotation is trivial. After scalar adjustment, $t'=rt$ with $r\equiv1\pmod{2^{a-1}A}$. Hence $r^2=1$ modulo $2^a$, proving equality of products.

Conversely, equal products give $t'=rt$ with $r=u'/u\equiv1\pmod{2^{a-1}A}$, since $r^{-1}=r$ modulo $2^a$. Let
$$g_a=g^{2^{a-2}},\qquad \rho(\zeta)=\zeta^2,\qquad
g_a\equiv1+2^{a-1}\beta_a\pmod{2^aA}.$$
The digit $\beta_2=1+\eta_3$ is nonzero of trace zero in $\mathbf F_8$. Squaring gives $\beta_3=\beta_2+\beta_2^2$ and $\beta_{a+1}=\beta_a$ for $a\geq3$. Each $\beta_a$ is nonzero of trace zero, so $\beta_a,\beta_a^2$ span the trace-zero plane. It follows that one of
$$1,\quad g_a,\quad\rho(g_a),\quad g_a\rho(g_a)$$
agrees with $r$ up to an odd scalar modulo $2^a$. That real unit carries both the kernel and its dual onto their counterparts. Smith lifting gives an integral Hodge isomorphism, and Corollary~\ref{cor:odd-real-degree-motives} gives the motive isomorphism.

The last-digit changes of a normal are parametrized by
$$\mathbf F_8^2/\mathbf F_2(u_0,v_0),$$
of dimension five over $\mathbf F_2$. Their changes in the product are given by the surjective map $(x,y)\mapsto v_0x+u_0y$ to $\mathbf F_8$. Thus its eight fibres each have four elements. The Hilbert statements follow as before.
\end{proof}

\begin{corollary}\label{cor:mixed-period-motives}
Let $D$ be supported on primes congruent to $2,3,4,5$ modulo seven. Among the underlying K3 surfaces of period-$D$ torsors of $J$, the partitions by unpaired integral $H^2$ and by integral Chow motive coincide. Each class has one member if $4\nmid D$, and four members if $4\mid D$. Distinct members of a class are not derived equivalent. Their equal-length Hilbert schemes have isomorphic integral Chow motives in every length.
\end{corollary}
\begin{proof}
At every prime in the support, the real cubic field has one unramified place of degree three, and the cyclotomic residue degrees are three or six. A primitive kernel hyperplane generates the full $O$-module, and its normal has annihilator $DO_F$ over the real order. Corollary~\ref{cor:odd-real-degree-motives} applies.

As in Theorem~\ref{thm:dyadic-quartets}, a global unit is real after multiplication by a seventh root. The kernel and dual conditions become multiplication of the projective normal by a real unit whose square is scalar modulo $DO_F$. Thus the number of underlying surfaces in one class is the size of the two-torsion in the image of $O_F^\times$ in
$$C_D=(O_F/DO_F)^\times/(\ZZ/D)^\times.$$
This action is free by the annihilator condition. Its two-primary action cannot identify distinct seventh-root orbits, whose orders divide seven.

For odd $p^a\parallel D$, the corresponding quotient has odd order
$$p^{2a-2}(p^2+p+1).$$
The dyadic quotient has no two-torsion at exponent at most one and has four elements of order dividing two at higher exponents, by the root-of-one calculation above. All four occur as reductions of the real units displayed in Theorem~\ref{thm:dyadic-quartets}. Raising them to an odd multiple of the orders of the odd-primary factors removes those factors and preserves the four dyadic residues. This proves the count. Distinct root-of-unity orbits of kernels are not Hodge isometric, hence not derived equivalent. Apply Theorem~\ref{thm:integral-hilbert-operation} for the last assertion.
\end{proof}

\subsection{Rational maps between the dyadic torsors}

The motive classes above also admit a geometric comparison. We construct maps of degree four between all thirty-two torsors at a fixed dyadic depth and prove that this degree is minimal.

Write $U$ for the hyperbolic plane and $A(c)$ for a lattice whose form is multiplied by $c$. For an even Hodge lattice $A$ of K3 type, of rank $2\leq r\leq6$ and signature $(2,r-2)$, with no nonzero rational $(1,1)$-classes, let $S(A)$ denote the projective K3 surface with transcendental lattice $A$. It exists and is unique up to isomorphism. Indeed $l(A^\vee/A)\leq r$, whereas the orthogonal complement in the K3 lattice has rank $22-r$. The primitive embedding, uniqueness of the indefinite complement in its genus and surjectivity onto its discriminant isometry group follow from \cite[Corollary~1.12.3 and Theorem~1.14.2]{Nikulin}. The period theorem gives existence; extension over the unimodular gluing, followed by root reflections and global Torelli, gives uniqueness \cite[Chapters~6 and~14]{HuybrechtsK3}.

\begin{theorem}\label{thm:two-involution-maps}
Let $M$ be such a lattice and suppose $M\otimes\ZZ_2$ admits a primitive isometric embedding in $U^3\otimes\ZZ_2$. For a surjection $z\colon M\to\ZZ/2^a$, $a\geq1$, set
$$K=\ker z,\qquad H=\ker(2z).$$
There are dominant rational maps
$$S(K)\dashrightarrow S(H(2)),\qquad S(H(2))\dashrightarrow S(K)$$
of degree two, each a quotient by a symplectic involution. Hence two kernels with the same $H$ give surfaces admitting dominant rational maps of degree four in both directions.
\end{theorem}
\begin{proof}
In the K3 lattice $U^3\oplus E_8(-1)^2$, interchange the last two summands. Its invariant lattice is $\Lambda=U^3\oplus E_8(-2)$. Put
$$P=U(2)^3\oplus E_8(-1),\qquad
q\colon\Lambda\longrightarrow P,\quad (u,x)\longmapsto(u,2x).$$
The map $q$ multiplies pairings by two, and its image is the intrinsic sublattice
$$D=\{v\in P:(v,P)\subset2\ZZ\}.$$
For a symplectic involution with this marking, $P$ is the orthogonal complement of the primitive closure of the eight exceptional curves on the resolved quotient, and $q$ is graph pushforward on invariants \cite[Proposition~1.8]{vanGeemenSarti}. The full graph pushforward is $(u,x,y)\mapsto(u,x+y)$. Its image has determinant $2^6$, the determinant of the exceptional complement, and is therefore the entire complement.

Let $j\colon B\hookrightarrow P$ be a primitive isometric embedding of a lattice of the stated kind, with its transported period, and put
$$A=\Lambda\cap q_{\QQ}^{-1}j(B_{\QQ}).$$
This is primitive in the K3 lattice, and $A(2)$ identifies with $j(B)\cap D$. The invariant algebraic subspace has signature $(1,13-r)$. No algebraic root is orthogonal to that entire subspace: such a root would be anti-invariant, whereas $E_8(-2)$ has no vector of square $-2$. Choose an invariant positive class off the root walls. Root reflections and a sign change make its chamber ample, and global Torelli realizes the swap as a symplectic involution, as in \cite[proof of Proposition~2.3]{vanGeemenSarti}. On the quotient, the rational transcendental space is $q(A_{\QQ})$: graph pushforward carries the period line to the period line, is adjoint to pullback on divisors, and the transcendental Hodge structure is simple. Its integral lattice is the saturation of $q(A)$ in $P$, namely $j(B)$. Thus we obtain $S(A)\dashrightarrow S(B)$ of degree two.

It suffices to prescribe $j$ at two. At every odd prime $p$, the unimodular lattice $P\otimes\ZZ_p$ contains six hyperbolic planes, by splitting over the residue field and lifting. In hyperbolic bases $e_i,f_i$, the vectors
$$e_i+\frac12\sum_jG_{ij}f_j$$
embed any rank-at-most-six lattice with Gram matrix $G$ primitively. The real signatures also permit the embedding. The Hasse--Minkowski theorem, applied successively to orthogonal basis vectors, gives a rational embedding. It is primitive and integral away from finitely many primes. At each exceptional prime use Witt extension to transport it to the prescribed local embedding, and pull back the ambient lattice by that isometry. Intersecting these local lattices in $P_{\QQ}$ gives a lattice in the genus of $P$, in which the rational embedding is primitive everywhere. Since $P$ is indefinite of rank fourteen and discriminant length six, it is unique in its genus \cite[Theorem~1.14.2]{Nikulin}. Transport back to $P$. The condition defining $D$ is intrinsic, so its prescribed inverse image at two is retained; at odd primes $D\otimes\ZZ_p=P\otimes\ZZ_p$.

Put $b=2^{a-1}$ and choose a basis $s,k_1,\ldots,k_{r-1}$ of $M\otimes\ZZ_2$ with $z(s)$ odd and $z(k_i)=0$. Thus $H\otimes\ZZ_2$ has basis $bs,k_i$, while $K\otimes\ZZ_2$ has basis $2bs,k_i$. We use the given embedding in $U^3\otimes\ZZ_2$ and the isometry $E_8(-1)\otimes\ZZ_2\simeq U^4\otimes\ZZ_2$, from the classification of even unimodular dyadic lattices \cite[Theorem~3.1]{AllcockGalMark}.

First take $B=H(2)$ and a hyperbolic pair $e,f$ in $E_8(-1)\otimes\ZZ_2$. Define
$$j(bs)=(0,e+b^2(s,s)f),\qquad j(k_i)=(k_i,2b(s,k_i)f).$$
The squares and pairings are those of $H(2)$, and the images are independent modulo two. Exactly the vectors with even $bs$-coefficient lie in $D\otimes\ZZ_2$. Thus $A(2)\simeq K(2)$, giving $S(K)\dashrightarrow S(H(2))$.

Next take $B=K$, embed $M\otimes\ZZ_2$ primitively in $E_8(-1)\otimes\ZZ_2$, and choose a primitive isotropic vector $u\in U(2)^3\otimes\ZZ_2$. Define
$$j(2bs)=(u,2bs),\qquad j(k_i)=(0,k_i).$$
This is again isometric and primitive. Its inverse image of $D\otimes\ZZ_2$ is $2H\otimes\ZZ_2$, since every $k_i$-coefficient must be even. The inherited form is $H(4)$, so $A\simeq H(2)$. This gives the reverse arrow. Composition proves the final assertion.
\end{proof}

\begin{lemma}\label{lem:degree-two-discriminant-bound}
If $V\dashrightarrow W$ is a dominant rational map of degree two between projective K3 surfaces with equal absolute transcendental discriminants, then
$$\rk T(V)\leq2\dim_{\mathbf F_2}(T(V)^\vee/T(V))[2].$$
\end{lemma}
\begin{proof}
The deck involution extends by minimality and fixes the pulled-back two-form, so it is symplectic. Write $f$ for the quotient map, using its graph for cohomological operations. Then
$$f^*f_*=1+\iota^*,\qquad f_*f^*=2.$$
The involution acts trivially on $T(V)$ by simplicity. For $C=f^*T(W)$ this gives
$$2T(V)\subset C\subset T(V),\qquad (C,T(V))\subset2\ZZ.$$
For the pairing assertion, $T(W)$ lies in the exceptional complement, which the preceding proof identifies with the full image of $f_*$; hence $C\subset(1+\iota^*)H^2(V,\ZZ)$. If $r=\rk T(V)$, equality of discriminants and scaling of the form give
$$[T(V):C]^2=2^r.$$
Thus $C/2T(V)$ has dimension $r/2$ and lies in the radical of the pairing on $T(V)/2T(V)$. Division by two identifies this radical with $(T(V)^\vee/T(V))[2]$, proving the inequality.
\end{proof}

\begin{corollary}\label{cor:minimal-degree-four}
Between any two distinct surfaces in the thirty-two-member family of Theorem~\ref{thm:dyadic-quartets}, the minimum degree of a dominant rational map is four, in either direction. Thus each such family consists of eight integral-motive quartets whose thirty-two members are linked by rational maps of degree four.
\end{corollary}
\begin{proof}
For the order-seven seed, $M$ has rank six and determinant seven. Its dyadic completion is even unimodular, with determinant $-1$ modulo eight, so $M\otimes\ZZ_2\simeq U^3\otimes\ZZ_2$ \cite[Theorem~3.1]{AllcockGalMark}. The fixed lower character gives the same $H$ for all lifts. Theorem~\ref{thm:two-involution-maps} therefore supplies maps of degree four.

A degree-one map would be an isomorphism by minimality, contradicting the non-derived-equivalence already proved. The transcendental discriminants are all $7\cdot2^{2a}$. Their dyadic discriminant groups have length at most two, from the cyclic successive quotients in
$$K\otimes\ZZ_2\subset M\otimes\ZZ_2\subset K^\vee\otimes\ZZ_2.$$
Lemma~\ref{lem:degree-two-discriminant-bound} excludes degree two, since $6>2\cdot2$.

A degree-three map would induce, by graph pullback, a rational Hodge scalar $c\in\QQ(\zeta)$ satisfying $c\bar c=3$: resolving the map adds only divisor classes, and the projection formula multiplies the transcendental pairing by the degree. But three is inert in $\QQ(\zeta)$, since its order modulo seven is six. Complex conjugation fixes the unique prime above three, so the valuation of $c\bar c$ there is even, whereas that of three is one. This excludes degree three and proves minimality.
\end{proof}

\subsection{An explicit obstruction on singular K3 surfaces}\label{subsec:singular-conductor}

Let $E\subset\CC$ be imaginary quadratic, with ring of integers $O$ and discriminant $D$. Fix an odd integer $f>1$ prime to $D$, and put
\[
R_f=\ZZ+fO,\qquad J_\gamma=\ZZ\gamma+fO,
\qquad b(x,y)=\operatorname{Tr}_{E/\QQ}(x\bar y),
\]
where $\gamma\in O$ has norm prime to $f$. Both lattices are even, positive definite and of discriminant $f^2|D|$. Orient them by the chosen embedding $E\subset\CC$, and let $S_R,S_\gamma$ be the associated singular K3 surfaces \cite{ShiodaInose}.

\begin{lemma}\label{lem:singular-conductor-lattices}
The lattice $J_\gamma$ is an invertible fractional $R_f$-ideal, its $O$-span is $O$, and its multiplier order is $R_f$. Moreover
\[
J_\gamma\oplus O\simeq R_f\oplus O
\]
as integral Hodge structures. The surfaces $S_\gamma$ and $S_{\gamma'}$ are derived equivalent if and only if they are isomorphic, if and only if
\[
\gamma'\equiv c\zeta\gamma\pmod{fO}
\]
for some $c\in(\ZZ/f\ZZ)^\times$ and $\zeta\in\mu(E)$.
\end{lemma}
\begin{proof}
At a prime dividing $f$, one has $J_{\gamma,p}=\gamma R_{f,p}$; at every other prime both local lattices are $O_p$. Hence $J_\gamma$ is locally principal over $R_f$, has $O$-span $O$, and has multiplier order $R_f$.

At primes dividing $f$, the matrix $\operatorname{diag}(\gamma,\gamma^{-1})$ carries $(R_f\oplus O)_p$ onto $(J_\gamma\oplus O)_p$. At the remaining primes use the identity. Strong approximation for $\operatorname{SL}_2$ over $E$ gives one rational matrix satisfying all these lattice conditions \cite[Theorem~7.12]{PlatonovRapinchuk}. Its entries act as Hodge endomorphisms, giving the stated Hodge isomorphism.

A Hodge isometry between $J_\gamma$ and $J_{\gamma'}$ is multiplication by $u\in E^\times$ with $u\bar u=1$. Taking $O$-spans shows that $u\in O^\times$, so $u\in\mu(E)$. Equality of the two cyclic subgroups modulo $fO$ is then precisely the displayed congruence. Derived Torelli and the classification of singular K3 surfaces give the remaining equivalences.
\end{proof}

\begin{theorem}\label{thm:singular-norm-test}
The following conditions are equivalent:
\begin{enumerate}
\item $N_{E/\QQ}(\gamma)$ is a square modulo every prime dividing $f$;
\item $R_{f,p}$ and $J_{\gamma,p}$ are Hodge isometric for every prime $p$;
\item $\nu([S_\gamma])=\nu([S_R])$.
\end{enumerate}
When they hold, there is a Hodge isometry
\begin{equation}\label{eq:singular-common-form}
H^2(S_\gamma,\ZZ)(1)\perp U\perp\mathbb H(O(1))
\simeq H^2(S_R,\ZZ)(1)\perp U\perp\mathbb H(O(1)).
\end{equation}
If the square condition fails, $S_\gamma$ and $S_R$ are not Lefschetz equivalent. The surfaces satisfying the three conditions form exactly
\begin{equation}\label{eq:singular-class-count}
|G_{R_f}|=\frac{2}{|\mu(E)|}\prod_{p^{a_p}\Vert f}
\frac{p^{a_p-1}\bigl(p-\left(\frac Dp\right)\bigr)}2
\end{equation}
isomorphism classes.
\end{theorem}
\begin{proof}
At $p\nmid f$ both lattices are $O_p$. At $p^a\Vert f$, a Hodge isometry is multiplication by a unit $u\in O_p$ with $u\bar u=1$ and $u\equiv c\gamma\pmod{p^aO_p}$ for a scalar unit $c$. Taking norms shows that $N(\gamma)$ has square residue modulo $p$. Conversely, if it does, Hensel's lemma supplies $c\in\ZZ_p^\times$ satisfying $c^2N(\gamma)=1$. Then $u=c\gamma$ has norm one and maps $R_{f,p}$ onto $J_{\gamma,p}$. This proves (1)$\Leftrightarrow$(2).

The implication (2)$\Rightarrow$(3) follows from Theorem~\ref{thm:exact-stable-form}, since the conductor is odd. Conversely, equality of the realizations gives stable middle Hodge isometry. Odd-prime cancellation, as in Proposition~\ref{prop:conductor-count}, gives the local isometry in (2); at two the lattices already agree.

To obtain the particular common form, give all lattices the Tate twist $(1)$ and suppress that twist temporarily. Consider the hermitian coefficient space with matrix
\[
\psi=\begin{pmatrix}1&0&0\\0&0&1\\0&1&0\end{pmatrix}.
\]
It acts on $E^{\oplus3}$, and the corresponding Hodge lattice is
\[
M=R_f\perp\mathbb H(O)=R_fe_0\oplus Oe_1\oplus O^\vee e_2,
\]
where $O^\vee$ is identified with the trace-dual lattice in $E$. For $p\mid f$, write the local norm-one unit as $u_p=a_p/\bar a_p$ with $a_p\in O_p^\times$. A unit representative in Hilbert's theorem 90 exists because $p$ is unramified in $E$: in the inert case a scalar power of $p$ removes its valuation, and the split case is immediate. The matrix $k_p=\operatorname{diag}(1,a_p,\bar a_p^{-1})$ preserves $M_p$ and has determinant $u_p$. Thus
\[
\operatorname{diag}(u_p,1,1)k_p^{-1}\in\operatorname{SU}(\psi)(\QQ_p)
\]
carries $M_p$ onto $(J_\gamma\perp\mathbb H(O))_p$. At primes outside $f$ use the identity. Strong approximation for the isotropic simply connected group $\operatorname{SU}(\psi)$ gives a global Hodge isometry between these two lattices.

It induces the required discriminant isometry on the transcendental parts. The lattices $\NS(S_R)\perp U$ and $\NS(S_\gamma)\perp U$ are indefinite of rank twenty-two, with discriminant length at most two; Nikulin's theorem lifts the prescribed discriminant isometry \cite[Theorem~1.14.2]{Nikulin}. Gluing gives \eqref{eq:singular-common-form}.

Every normalized ideal with $O$-span $O$ is determined by a unit line modulo $fO$. The Chinese remainder theorem represents every tuple of such lines by some $\gamma\in O$ prime to $f$. Thus the realization class consists exactly of the surfaces in the theorem. Its derived classes are isomorphism classes by Lemma~\ref{lem:singular-conductor-lattices}; Theorem~\ref{thm:exact-stable-form} and Proposition~\ref{prop:cm-conductor-formula} give \eqref{eq:singular-class-count}. Finally, a failed realization equality excludes Lefschetz equivalence by Proposition~\ref{prop:form-realization}.
\end{proof}

\begin{example}\label{ex:gaussian-conductor}
Take $E=\QQ(i)$ and $\gamma=1+i$. The lattices of $S_R=:S_f$ and $S_\gamma=:S'_f$ have Gram matrices
\[
T_{S_f}=\begin{pmatrix}2&0\\0&2f^2\end{pmatrix},\qquad
T_{S'_f}=\begin{pmatrix}4&2\\2&f^2+1\end{pmatrix}.
\]
For the second matrix use the basis $1+i$, $fi-\frac{f-1}{2}(1+i)$. No unit multiple of $1+i$ is scalar modulo $f$, so the surfaces are never derived equivalent. In fact their integral transcendental Hodge structures are not isomorphic: any Hodge isomorphism would, after taking $O$-spans, be multiplication by a unit of $O$, giving the same excluded congruence. They are nevertheless isogenous, have equal transcendental discriminants, and have equal transcendental classes in the split Grothendieck group by Lemma~\ref{lem:singular-conductor-lattices}.

Since $N(1+i)=2$, Theorem~\ref{thm:singular-norm-test} excludes Lefschetz equivalence whenever a prime divisor of $f$ is congruent to $3$ or $5$ modulo eight. For example, the pairs
\[
\left(\begin{pmatrix}2&0\\0&18\end{pmatrix},\begin{pmatrix}4&2\\2&10\end{pmatrix}\right),
\qquad
\left(\begin{pmatrix}2&0\\0&50\end{pmatrix},\begin{pmatrix}4&2\\2&26\end{pmatrix}\right)
\]
are distinguished by the integral Poincar\'e-form realization. If every prime divisor of $f$ is congruent to $1$ or $7$ modulo eight, the two surfaces have equal realizations and satisfy \eqref{eq:singular-common-form}. At $f=7$ their Gram matrices are $\operatorname{diag}(2,98)$ and $\left(\begin{smallmatrix}4&2\\2&50\end{smallmatrix}\right)$, and \eqref{eq:singular-class-count} equals two. These are exactly the two isomorphism classes in that realization class.
\end{example}

\subsection{Indices and genus-one fibrations}\label{subsec:relative-rigidity}

For a proper variety $V$ over a field $k$, its index $\operatorname{ind}(V)$ is the positive generator of the image of $\deg\colon\CH_0(V)\to\ZZ$.

\begin{lemma}\label{lem:universal-index}
Let $k$ be a field of characteristic zero, and let $V,W$ be smooth projective geometrically connected $k$-varieties of the same dimension. If $V$ and $W$ are Lefschetz equivalent over $k$, then
$$
\operatorname{ind}(V_F)=\operatorname{ind}(W_F)
$$
for every field extension $F/k$.
\end{lemma}
\begin{proof}
Let $\mathcal N_k$ be the additive category of integral numerical motives with all Tate twists. Its morphism groups are finitely generated and torsion-free. Indeed, a Weil cohomology bounds the dimension of the corresponding rational numerical cycle space. Choose finitely many complementary integral cycles whose pairings detect this rational space. The integral numerical group injects, by these pairings, into a finite product of copies of $\ZZ$.

The blow-up formula and Bittner's presentation give a homomorphism from $K_0(\Var_k)$ to the split Grothendieck group of $\mathcal N_k$, sending a smooth projective variety to its numerical motive. The image of $\LL$ is the invertible Tate motive. Thus the assumed relation makes the motives of $V$ and $W$ stably isomorphic. The proof of Lemma~\ref{lem:completed-cancel} applies to this additive category and gives an isomorphism after completion at every prime $p$.

Write $d=\dim V$. An inverse pair of completed numerical correspondences is represented by
$$
\Gamma\in\CH^d(V\times W)_{\mathrm{num}}\otimes\ZZ_p,
\qquad
\Sigma\in\CH^d(W\times V)_{\mathrm{num}}\otimes\ZZ_p.
$$
The multiplicity $a$ defined by $\operatorname{pr}_{V*}\Gamma=a[V]$ is unchanged by numerical equivalence and is multiplicative under composition. The inverse identities imply $a\in\ZZ_p^\times$. Choose an integral cycle approximating $\Gamma$ modulo $p$. Its multiplicity is an integer prime to $p$, and its action on zero-cycles multiplies degrees by that integer. Hence
$$
v_p(\operatorname{ind}W)\le v_p(\operatorname{ind}V).
$$
Use $\Sigma$ for the reverse inequality. This proves equality over $k$. Base change preserves the given Grothendieck-ring relation, so the same argument applies over every $F$.
\end{proof}

\begin{proposition}\label{prop:abelian-torsor-rigidity}
Let $A/k$ be an abelian variety over a field of characteristic zero with $\End_k(A)=\ZZ$. Let $P,Q$ be torsors under $A$, with classes $\xi,\eta\in H^1(k,A)$. If $P$ and $Q$ are Lefschetz equivalent, then
$$
\langle\xi\rangle=\langle\eta\rangle\subset H^1(k,A).
$$
\end{proposition}
\begin{proof}
Over $k(P)$, the torsor $P$ has a point and index one. Lemma~\ref{lem:universal-index} implies that $Q_{k(P)}$ has index one. The period of an abelian torsor divides the degree of every zero-cycle, by restriction and corestriction; thus $Q_{k(P)}$ is trivial. There is a rational map $P\dashrightarrow Q$.

Over a separable closure, translate both torsors to $A$. The rational map extends to a morphism and is a translation followed by an endomorphism of $A$ \cite[Theorem~3.2 and Corollary~3.7]{MilneAV}. Its linear part descends to $k$, by uniqueness, and hence is multiplication by some integer $m$. Equivariance of the map gives $\eta=m\xi$. Interchanging $P$ and $Q$ gives the opposite inclusion of cyclic subgroups.
\end{proof}

\begin{theorem}\label{thm:relative-k3-rigidity}
Let $J\to\mathbb P^1_{\CC}$ be an elliptic K3 surface with section and nonconstant $j$-invariant. Let $X,Y\to\mathbb P^1$ be genus-one K3 fibrations with relative Jacobian $J$. If their generic fibres are Lefschetz equivalent over $\CC(\mathbb P^1)$, then $X$ and $Y$ are derived equivalent.
\end{theorem}
\begin{proof}
Put $K=\CC(\mathbb P^1)$ and $E=J_K$. The nonconstant $j$-invariant implies $\End_{\overline K}(E)=\ZZ$: an elliptic curve with complex multiplication has algebraic, and hence constant, $j$-invariant. Proposition~\ref{prop:abelian-torsor-rigidity} shows that the two generic torsor classes generate the same cyclic subgroup of $H^1(K,E)$.

The Tate--Shafarevich description identifies the classes of these fibrations with Brauer characters $\alpha,\beta\in\Br(J)=\Hom(T_J,\QQ/\ZZ)$ and injects them into $H^1(K,E)$ \cite[Section~4]{MS}. Their cyclic subgroups are equal, so $\ker\alpha=\ker\beta$. The transcendental lattices of the two K3 surfaces are these kernels, with the same pairing and Hodge structure. Derived Torelli proves the assertion.
\end{proof}

\begin{corollary}\label{cor:relative-counterexamples}
Two non-derived-equivalent genus-one K3 torsors of an elliptic K3 surface with nonconstant $j$-invariant have generic fibres which are not Lefschetz equivalent. In particular, this applies to the pairs in Theorem~\ref{thm:integral-motive-example}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:relative-k3-rigidity}. For the displayed Weierstrass surface in Theorem~\ref{thm:integral-motive-example}, the formula
$$
j(u)=1728\,\frac{4u^9}{4u^9+27u^{16}}
$$
is nonconstant.
\end{proof}

\subsection{Hyperk\"ahler factors modulo the Lefschetz class}\label{subsec:stable-birational}

Let $\mathrm{SB}$ be the multiplicative monoid of stable birational classes of smooth projective connected complex varieties. We use the isomorphism
$$
K_0(\Var_{\CC})/(\LL)\simeq\ZZ[\mathrm{SB}]
$$
of Larsen and Lunts \cite[Section~2]{LarsenLunts}.

\begin{theorem}\label{thm:hyperkahler-factor}
Let $S_1,S_2$ be projective irreducible holomorphic symplectic manifolds, and let $W_1,W_2$ be smooth projective connected varieties. If $S_1\times W_1$ and $S_2\times W_2$ are stably birational, then one of the following holds:
\begin{enumerate}
\item $S_1$ and $S_2$ are birational, and $W_1,W_2$ are stably birational;
\item there is a smooth projective connected variety $V$ such that $W_1$ is stably birational to $S_2\times V$ and $W_2$ is stably birational to $S_1\times V$.
\end{enumerate}
In particular, multiplication by the stable birational class of a hyperk\"ahler variety is injective on $\mathrm{SB}$.
\end{theorem}
\begin{proof}
Absorb projective-space factors into $W_1,W_2$, so there is a birational map
$$
F\colon S_1\times W_1\dashrightarrow S_2\times W_2.
$$
Write $\dim S_i=2n_i$, and choose holomorphic symplectic forms $\sigma_i$. Holomorphic forms are birational invariants of smooth projective varieties. Since $H^{1,0}(S_1)=0$ and $H^{2,0}(S_1)=\CC\sigma_1$, the pullback under $P=\operatorname{pr}_{S_2}\circ F$ has the form
$$
P^*\sigma_2=c\sigma_1+\beta,\qquad \beta\in H^0(W_1,\Omega^2_{W_1}).
$$

Suppose first that $n_1=n_2=n$. The component of bidegree $(2n,2)$ in $(c\sigma_1+\beta)^{n+1}=0$ is $(n+1)c^n\sigma_1^n\otimes\beta$. Thus either $c=0$ or $\beta=0$. They cannot both vanish, since $P$ is dominant and generically submersive. On this locus, the radical of $P^*\sigma_2$ is the kernel of $dP$. If $\beta=0$, the map $P$ is constant on the $W_1$-fibres and factors through $S_1$. If $c=0$, it factors through $W_1$. These factorizations follow from the vanishing of the corresponding differentials in characteristic zero and connectedness of the general product fibres.

In the first case the resulting map $f\colon S_1\dashrightarrow S_2$ is generically finite. The field $\CC(S_2)$ is algebraically closed in $\CC(S_2\times W_2)=\CC(S_1\times W_1)$. Its finite subextension $\CC(S_1)$ is therefore equal to it. Thus $f$ is birational. Restrict $F$ to a general fibre over $S_2$ to obtain a birational map between $W_1$ and $W_2$.

If both the forward and inverse projections factor through the opposite $W$-factors, write them as $f\colon W_1\dashrightarrow S_2$ and $g\colon W_2\dashrightarrow S_1$. Then $F$ is birational over $S_1\times S_2$, with base maps $(\operatorname{pr}_{S_1},f)$ and $(g,\operatorname{pr}_{S_2})$. Choose general points $s_1\in S_1$ and $s_2\in S_2$. Restriction over $s_1$, as a birational map over $S_1$, gives
$$W_1\dashrightarrow S_2\times g^{-1}(s_1).$$
Restriction over $s_2$, as a birational map over $S_2$, gives
$$S_1\times f^{-1}(s_2)\dashrightarrow W_2.$$
Restriction over $(s_1,s_2)$ identifies $f^{-1}(s_2)$ and $g^{-1}(s_1)$ birationally. These general fibres are geometrically integral, since the respective base function fields are algebraically closed in the total function fields. Taking a smooth projective model $V$ proves the second alternative.

If the inverse projection instead factors through $S_2$, the preceding case applied to $F^{-1}$ gives the first alternative. This proves the assertion in equal dimensions and, by taking $S_1=S_2$, proves cancellation of an equal hyperk\"ahler factor.

Now suppose $n_1>n_2$. The component of bidegree $(2n_2+2,0)$ in $(c\sigma_1+\beta)^{n_2+1}=0$ is $c^{n_2+1}\sigma_1^{n_2+1}$. Since the symplectic power is nonzero, $c=0$. Thus $P$ factors through a dominant rational map $W_1\dashrightarrow S_2$. Restrict over a general point of $S_2$. This gives $W_2$ birational to $S_1\times V$ for a smooth projective model $V$ of its general fibre. Substitute into the original product relation and cancel the equal factor $S_1$, using the equal-dimensional case. It follows that $W_1$ is stably birational to $S_2\times V$. The case $n_2>n_1$ is symmetric.
\end{proof}

\begin{corollary}\label{cor:sb-polynomial-freeness}
Let $S_1,\ldots,S_r$ be pairwise nonbirational projective hyperk\"ahler varieties, and let $s_i$ denote their stable birational classes. Then $\ZZ[\mathrm{SB}]$ is a free module over the polynomial ring $\ZZ[s_1,\ldots,s_r]$. In particular, every nonzero polynomial in these classes is a non-zero-divisor in $\ZZ[\mathrm{SB}]$.
\end{corollary}
\begin{proof}
For $w\in\mathrm{SB}$, let $m_i(w)$ be the largest integer $m$ such that $w=s_i^m v$ for some $v\in\mathrm{SB}$. This integer is finite: the stable birational invariant $h^{2,0}$ is at least $m$ on $S_i^m\times V$. Equal-factor cancellation gives
$$
m_i(s_iw)=m_i(w)+1.
$$
For $j\ne i$, the second alternative of Theorem~\ref{thm:hyperkahler-factor}, applied successively to an equality $s_i^m v=s_jw$, gives $m_i(s_jw)=m_i(w)$. The first alternative is excluded by the nonbirational hypothesis.

Every class therefore has a unique expression
$$
w=s_1^{m_1(w)}\cdots s_r^{m_r(w)}u,
\qquad m_i(u)=0\quad(1\le i\le r).
$$
Existence follows by removing the factors in any order, and uniqueness follows from cancellation. These residual classes $u$ form a basis of the stated free module. A polynomial ring over $\ZZ$ is a domain, so its nonzero elements act injectively on a free module.
\end{proof}

\begin{corollary}\label{cor:annihilator-divisibility}
Let $X,Y$ be nonbirational projective hyperk\"ahler varieties. If $a\in K_0(\Var_{\CC})$ satisfies $a([X]-[Y])=0$, then $a\in(\LL)$. Moreover, every pair $S,S'$ in Theorem~\ref{thm:integral-motive-example} satisfies
$$
[S^{[n]}]\ne[S'^{[n]}],\qquad
[\operatorname{Sym}^nS]\ne[\operatorname{Sym}^nS']
\quad\text{in }K_0(\Var_{\CC})/(\LL)
$$
for every $n\ge1$.
\end{corollary}
\begin{proof}
Reduce the annihilator relation modulo $\LL$ and apply Corollary~\ref{cor:sb-polynomial-freeness} to the polynomial $s_X-s_Y$. For the examples, a birational map between the Hilbert schemes would give an integral Hodge isometry of their degree-two Beauville lattices, hence of $T_S$ and $T_{S'}$, contrary to their construction. Theorem~\ref{thm:hyperkahler-factor} also excludes stable birationality. Finally, G\"ottsche's formula shows $[S^{[n]}]\equiv[\operatorname{Sym}^nS]\pmod{\LL}$: the unique partition of length $n$ is $1+\cdots+1$.
\end{proof}

\end{document}